\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hmargin=1.04in,vmargin=0.93in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{1E405D}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\Aspace}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\LL}{\mathbb L}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ac}{\operatorname{ac}}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\cM}{\mathcal M}
\newcommand{\cX}{\mathcal X}
\newcommand{\CY}{Calabi--Yau}
\title[Motivic poles of K3 degenerations]{Motivic poles and monodromy of K3 surface degenerations}
\address{Department of Mathematics, KU Leuven, Celestijnenlaan 200B,
3001 Leuven, Belgium; YMSC, Tsinghua University, 100084 Beijing, China;
BCAM, Mazarredo 14, 48009 Bilbao, Spain}
\email{nero.budur@kuleuven.be}
\date{13 December 2026}
\usepackage{booktabs,tabularx}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\begin{document}

\begin{abstract}
We prove the motivic monodromy conjecture for every projective K3
surface over \(\C((t))\). Each denominator in a suitable presentation of
the equivariant zeta function gives an eigenvalue on the second
cohomology of the original generic fibre. The proof uses a ramified
model to find the denominators and periods on exceptional surfaces to
recover their inertia characters. In arbitrary dimension we show that
the conjecture for anticanonical pencils implies the local eigenvalue
conjecture for isolated hypersurface singularities. We bound the orders
of all poles other than the largest and treat two further classes of
Calabi--Yau degenerations. Finally we determine which data of a model
recover the zeta function. Two double octics with identical numerical
dual complexes and topological zeta functions have different motivic
poles.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Which monodromy does a ramified model see?}
A loop around the origin of a punctured disc acts on the cohomology
of a nearby fibre. Write \(M\) for this monodromy. To simplify a
degeneration one often replaces \(t\) by \(s^e\). A loop in the
\(s\)-disc now acts by \(M^e\). In particular all eigenvalues of
order dividing \(e\) give the same eigenvalue after the change of
parameter. How can we use the simpler model to find the eigenvalues
of \(M\)?

Consider the smoothing of an ordinary double point
\[
               xy=z^2+t,\qquad \omega=\frac{dx}{x}\wedge dz .
\]
Here \(\omega\) denotes the residue form on a smooth fibre.
Set \(t=s^2\) and \((x,y,z)=s(X,Y,Z)\). On this chart
\[
       XY=Z^2+1,\qquad \omega=s\,\frac{dX}{X}\wedge dZ .
\]
The two roots \(Z=\pm i\) determine a sphere on the affine
quadric. Over the segment joining them take the circles
\(|X|=|Y|\), which collapse at the endpoints. The integral of
\(s^{-1}\omega\) on this sphere is, up to orientation,
\(2\pi i\,(i-(-i))\ne0\). The deck transformation \(s\mapsto-s\)
negates \(X,Y,Z\) and acts by \(-1\) on this class.
The period has detected precisely the sign lost on passing to
\(M^2\).

For a K3 surface the main difficulty is to carry out both parts of
this calculation globally. We must find a set of denominators on
the model over \(t\), and we must show that the local period classes
detect eigenvalues in the cohomology of the proper generic fibre.
We do this over \(\C((t))\), where a family need not be given by
convergent power series.

\subsection{The conjecture and the K3 theorem}
Let \(R=\C[[t]]\), \(K=\C((t))\), and let \(X\) be a smooth,
proper, geometrically connected variety over \(K\) with trivial
canonical bundle. We use Calabi--Yau in this sense. Choose a volume
form \(\omega\), also called a gauge form. This is a nowhere
vanishing differential form of top degree.
The equivariant motivic zeta function \(Z_{X,\omega}(T)\) records
the motivic volumes obtained after the substitutions \(t=s^m\),
\(m\geq1\), with the action of \(\mu_m\) by rotation of \(s\).
We recall its model formula in \eqref{eq:snc}.

A denominator factor \(1-\LL^{-\nu}T^N\), with
\(\LL=[\Aspace^1]\), \(N>0\) and \(\nu\in\Z\), has
\emph{signed slope} \(-\nu/N\). Its \emph{phase} is
\(\exp(-2\pi i\nu/N)\). The motivic monodromy conjecture of
Halle and Nicaise \cite{HN} asks for a presentation of the zeta
function in which all these phases are eigenvalues of a topological
generator of inertia on \(H^*(X_{\overline K},\Q_\ell)\).
We identify roots of unity in the two coefficient fields.
In the complex analytic setting this is the monodromy of the nearby
fibres. Replacing \(\omega\) by \(t^j\omega\) translates each signed
slope by \(-j\), preserving its phase. We retain the finite cyclic
actions in the coefficient ring and invert only the affine-line
class \(\LL\). We call this the \emph{raw equivariant ring}.

Halle and Nicaise determine the largest pole and its order and
prove the eigenvalue assertion for this pole
\cite[Theorems~3.2.3 and~3.3.3]{HN}. For K3 surfaces the full
conjecture was known in several geometric cases, summarized in
Table~\ref{tab:Kscope}. Lunardon and Nicaise
\cite[Section~3.3]{LN} point out that even the case of arbitrary
finite monodromy remained open in their account. In this case a
ramified extension can erase the entire action under study.

\begin{theorem}[Projective K3 surfaces]\label{th:k3}
For every projective K3 surface \(X/\C((t))\) and every volume form
\(\omega\), the series \(Z_{X,\omega}(T)\) has a presentation in the
raw equivariant ring in which each denominator phase occurs on
\(H^2(X_{\overline K},\Q_\ell)\) for the original inertia generator.
\end{theorem}

\begin{table}[htbp]
\caption{The monodromy property for K3 surfaces. The earlier cases
are reviewed in \cite[Section~3.3]{LN}.}
\label{tab:Kscope}
\centering\small\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}YY@{}}
\toprule
Geometric hypothesis & What it gives\\
\midrule
A Galois-equivariant Kulikov model after extension, including the
case of Kummer surfaces &
One pole suffices, so the largest-pole theorem applies.\\
\addlinespace
A triple-point-free model, or a regular proper model over \(R\)
with at worst rational double points on the reduced fibre &
The monodromy property also holds in these classes, where there
can be several poles.\\
\addlinespace
Any projective K3 surface over \(K\) &
Theorem~\ref{th:k3} accounts for all required phases on \(H^2\),
with no assumption on a model or the monodromy action.\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{What has to descend}
The coefficient ring is
\[
 \cM_{\C}^{\hat\mu}
   = K_0^{\hat\mu}(\operatorname{Var}_{\C})[\LL^{-1}],
      \qquad \hat\mu=\varprojlim_m\mu_m .
\]
An action factors through a finite group of roots of unity.
We use the equivariant scissor and affine-bundle relations.
The identities we need must hold in this ring before taking Euler
characteristics or Hodge--Deligne polynomials.

On a proper regular \(R\)-model \(\cX\) with strict normal crossings
(SNC) special fibre, write
\[
 \cX_0=\sum_i N_iE_i,\qquad
 \nu_i=\ord_{E_i}(\omega\wedge d\log t)+1.
\]
Thus a component of multiplicity one where the relative form is
regular and nonvanishing has \(\nu_i=0\). Let \(E_I^\circ\) be
the locus on exactly the components indexed by \(I\). Locally
\(t=u\prod_{i\in I}y_i^{N_i}\) with \(u\) a unit. The choices
of a \(\gcd_{i\in I}N_i\)-th root of \(u^{-1}\) on \(E_I^\circ\)
glue to the \emph{angular cover} \(\widetilde E_I^\circ\), with
its multiplication action. The model formula \cite{HN,BN} is
\begin{equation}\label{eq:snc}
 Z_{X,\omega}(T)=
 \sum_{I\ne\varnothing}(\LL-1)^{|I|-1}
 [\widetilde E_I^\circ]\prod_{i\in I}
 \frac{\LL^{-\nu_i}T^{N_i}}{1-\LL^{-\nu_i}T^{N_i}}.
\end{equation}

We bound the order at a slope by exhibiting a denominator with
at most that many factors of the given slope, counted with
repetition, and a polynomial numerator. A simultaneous bound uses
one presentation for all slopes. This convention avoids assuming
unique cancellation of factors in a ring with zero divisors.

\paragraph{How the local period enters the proof.}
After a ramified extension, a suitable K3 model has a common
initial weight. The remaining singularities lead to two local
calculations. At a rational double point (of type \(A\), \(D\) or \(E\)) we rescale
the variables until the first nonzero deformation term appears. Along a double
curve the analogous operation separates the first distinct leading
terms of the roots of a one-variable polynomial. In either case
we obtain an affine surface on which the rescaled two-form has a
nonzero period, as in the opening example. The remaining surface
singularities have smaller total rank.

Two descents are needed. We calculate \eqref{eq:snc} on the
quotients of these modifications over \(t\), which keeps the
angular covers. For cohomology, suppose \(t=s^e\) and the form on
a new component has order \(q\) in \(s\). Its leading form is
the restriction of \(s^{-q}\omega\). Its transformation under the
stabilizer supplies the character for the signed slope \(-q/e\).
The map from compactly supported to ordinary cohomology of the
smooth part of the exceptional surface factors through the nearby
cohomology of the proper model. This is how we show that the
character survives on \(H^2\).

\subsection{From a global degeneration to a local singularity}
For a hypersurface germ \(f\) the local zeta function counts jets
with prescribed centre and first nonzero coefficient of \(f\)
equal to one. The local conjecture asks for phases occurring on
the cohomology of Milnor fibres at points arbitrarily near the
centre. Can one recover this assertion from the conjecture for
proper varieties with trivial canonical bundle?

\begin{theorem}[Reduction from global to local monodromy]\label{th:local-global}
Suppose the full equivariant motivic monodromy conjecture holds for
projective Calabi--Yau degenerations of arbitrary dimension.
Then the local equivariant motivic monodromy conjecture, in its
eigenvalue form, holds for every isolated complex hypersurface germ.
It suffices to assume the global statement for anticanonical
hypersurface pencils with regular total space and exactly one
isolated singular point on the special fibre.
\end{theorem}

The point of allowing the dimension to increase is that an
anticanonical hypersurface in \(\PP^N\) has degree \(N+1\).
The replacement \(f\mapsto f+uv\) adds two variables and keeps
the Milnor number fixed. After enough such replacements the
available degree suffices to prescribe a jet determining the
analytic germ. A general pencil with this jet is smooth away
from the chosen point on its central fibre. All nearby cycles
of eigenvalue different from one are therefore concentrated at
that point. The remaining step is motivic. We invert the
quadratic suspension formula away from integral slopes inside
the equivariant ring. Thus the reduction uses a range of
dimensions even for a single local problem.

\subsection{How often can a smaller pole occur?}
For a degeneration of relative dimension \(n\), at most \(n+1\)
components in \eqref{eq:snc} meet. Call \(\nu_i/N_i\) the
weight of \(E_i\), so that the minimum weight gives the largest
signed pole. Nicaise and Xu \cite[Theorem~5.4]{NXpoles} exclude
an intersection of \(n+1\) components of the same weight above
the minimum. This leaves up to \(n\) equal-weight factors along
a curve.

\begin{theorem}[Nonlargest orders]\label{th:order}
Let \(X/K\) be smooth, projective and geometrically connected of dimension
\(n\geq2\), with \(K_X\simeq\mathcal O_X\). There is a simultaneous presentation of
\(Z_{X,\omega}\) in the raw equivariant ring in which each signed slope other than
the largest occurs with order at most \(n-1\). In particular all nonlargest poles
for a threefold have order at most two.
\end{theorem}

The improvement by one comes from adding the contribution of the
open curve to those of the points where it meets further components.
We show that its compactified angular cover is a union of rational
curves and determine the ramification at those points. This gives
a divisibility in the numerator of \eqref{eq:snc} before any
realization. In particular every pole other than the largest is
simple for a projective K3 surface.

\subsection{Two classes in higher dimension}
The first class has isolated singularities. The tangent cone may
itself be singular. The relevant numerical condition is on the
gap between the first two degrees in the local equation.

\begin{theorem}[Divisible L\^e--Yomdin degenerations]\label{th:ly}
Let a projective \(\CY\) degeneration of relative dimension \(n\geq2\) have regular
total space and reduced central fibre with only isolated singularities. At every
such point suppose the local parameter map \(f\) has a L\^e--Yomdin expansion
\[
 f=f_m+f_{m+b}+\text{terms of degree \(>m+b\)},\qquad b>0,
\]
where the degree-\(m\) projective hypersurface \(B=V(f_m)\subset\PP^n\) is reduced
with isolated singularities and \(f_{m+b}\) does not vanish at those singularities.
Require \(b\) to be divisible by \(m\) and by all the multiplicities in embedded log
resolutions of the local equations of \(B\) at its singular points. The integer
\(b\) and the degree \(m\) may vary between singular points of the central fibre.

Then the equivariant motivic monodromy conjecture holds over the original parameter.
No weighted-homogeneity or nondegeneracy assumption on the singularities of \(B\) is
required.
\end{theorem}

Artal Bartolo, Gonz\'alez P\'erez, Gonz\'alez Villa and Le\'on
Cardenal \cite{AGGL} obtain motivic and topological formulas for
L\^e--Yomdin singularities and prove the topological monodromy
assertion for surfaces in this class. Under the divisibility
hypothesis we can compare the denominators with the nearby
characters of the original proper degeneration in every dimension.

The second class has a curve of singularities. The transverse
equation \(x^2-zy^2+z^d=0\) has type \(D_{d+1}\).
We allow both the constant term and the coefficient of \(y\)
to vary in a smoothing. Completing the square in \(y\) then
introduces a pole along \(z=0\). Treating that region separately
is essential for identifying the required denominators.

\begin{theorem}[Mixed transverse \(D\)-type curves]\label{th:D}
Let a projective Calabi--Yau threefold degeneration have reduced
central fibre, smooth away from disjoint smooth proper curves of
genus at least two. Assume the generic fibre is smooth over
\(\C((t))\) and that along each curve the family admits, over the
original parameter \(t\), the charts of Definition~\ref{def:Dcharts}
of the form
\[
           x^2-zy^2+B(w,t)y+P(z,w,t)=0,\qquad
           P(z,w,0)=\text{unit}\cdot z^d,\qquad d\ge3.
\]
Then the equivariant motivic monodromy conjecture holds in the
raw ring over the original parameter.
\end{theorem}

The chart conditions specify how the first nonzero coefficients
can vanish at exceptional points and which faces must be Newton
nondegenerate. They allow either ordering of the \(t\)-orders of
\(B\) and \(P(0,w,t)\). The theorem only concerns the indicated
smoothings.

\subsection{How much of a model determines the poles?}
Formula \eqref{eq:snc} uses multiplicities, logarithmic orders and
a cyclic cover of each open stratum. A priori the last two data
refer to the ambient model and the map to the base. In fact one
can recover them from a single scheme over \(\C\).

\begin{theorem}[Determination by the special fibre]\label{th:fibre}
Let \(\cX,\cX'\) be proper regular \(R\)-models with strict normal crossings special
fibres and with smooth geometrically connected \(K\)-trivial generic fibres. If
\(\cX_0\simeq\cX'_0\) as schemes over \(\C\), then the raw equivariant motivic zeta
functions agree up to an integral shift of the volume form. Equivalently, they agree
when the minimum logarithmic weight is normalized to lie in \([0,1)\).
\end{theorem}

For example, when a component has multiplicity at least two,
its first infinitesimal neighbourhood lies in the special fibre.
This recovers its conormal line. Exactly these lines enter the
construction of a nontrivial angular cover. The regularity of the
model and the scheme structure of the fibre are important here.

How far can one go using only the incidence complex of the
components, decorated by their multiplicities and logarithmic
orders? Even adding the topological zeta function leaves an
ambiguity. The example uses double covers of \(\PP^3\) branched
over octic surfaces.

\begin{theorem}[Two double octics]\label{th:test}
There are two projective \(\CY\) threefold degenerations with the
same reduced central variety, the same smooth singular curve, and
the same analytic smoothing germs at the exceptional points of
that curve. They admit strict normal crossings models over the
original parameter with identical decorated dual complexes.
Both topological zeta functions equal
\[
                  -\frac{168}{s}-\frac{128}{s+2}.
\]
The signed Hodge--Deligne pole sets are \(\{0,-2\}\) and
\(\{0,-1,-2\}\), respectively. The pole at \(-1\) is absent
from the first raw equivariant function and present in the second.
\end{theorem}

The distinction is the monodromy of a square root along the
singular curve. In one family the square root can be chosen
globally. In the other it defines a connected double cover.
Both have the same local behaviour at the exceptional points.
The additional pole has phase \(1\), in agreement with the
monodromy conjecture. This comparison concerns the information
lost on passing to numerical data, a different question from
the obstructions to smooth fillings in \cite{LN}.

\subsection{What two moving marks record}
There is also a way to recover coefficients directly on certain
formal charts. On a source with coordinate \(z\), mark \(0\)
and \(s\) and let \(s\) tend to zero. A product
\(UV=z^g(z-s)^g A\) with \(A\) a unit illustrates the information
in the collision. If \(U\) is nonzero at the first mark and
\(V\) at the second, unique factorization forces
\[
             U=(z-s)^g a,\qquad V=z^g b,\qquad ab=A
\]
for units \(a,b\). Thus the order in the separation \(s\) recovers
\(g\), and the two signed leading coefficients recover \(A(0,0)\).
This uses the existence of a single lift over \(\Spec\C[[z,s]]\).

A tube consists of the sections with centre in a prescribed
constructible part of the special fibre, allowing ramification of
the base. On a log-toroidal tube the parameter is a monomial
times a unit in local toroidal coordinates.

\begin{theorem}[Two-mark reconstruction]\label{th:lift}
Suppose a proper model admits a finite constructible partition of the centres of its
ramified sections, with each formal tube either log-toroidal or given in
algebraically compatible marked coordinates by
\[
 \prod_{i=1}^{r}U_i^{e_i}=F(x,t),\qquad r\geq2,\quad e_i\geq1.
\]
Assume the generic fibre is smooth and keep the standard relative residue gauge, up
to a unit and a known integral power of \(t\). On the product tubes keep the marked
base directions and the following information about lifts in families. A pair of
finite records at two moving source marks is allowed only if it extends to an actual
formal solution over the whole two-mark source.

These data, together with the angular coefficients on the log-toroidal tubes,
determine every coefficient of \(Z_{X,\omega}\) in \(\cM_{\C}^{\hat\mu}\). For a
class with coarse bounds for the degree of the numerator and of an admissible
binomial denominator, finitely many of the reconstructed coefficients determine the
entire raw zeta function and hence its pole set. For a known bounded Newton support,
the same two-mark relations also recover the angular initial polynomials of \(F\).
\end{theorem}

The hypothesis keeps the relation of extendability in families,
including its dependence on the chosen base coordinates. An
abstract cohomological fusion algebra does not supply these data
by definition. Recovery of the series gives no general algorithm
for testing equality in the Grothendieck ring.

\subsection*{Organization}
Section~\ref{sec:k3} proves the K3 theorem.
Section~\ref{sec:local-global} constructs the anticanonical pencils
and descends through the suspensions. Sections~\ref{sec:order} and
\ref{sec:ly} treat nonlargest orders and L\^e--Yomdin gaps.
Sections~\ref{sec:fibre} and \ref{sec:double} compare the information
in the scheme fibre and in its numerical complex.
Section~\ref{sec:lift} proves the reconstruction from moving marks.
Section~\ref{sec:norm} treats the transverse \(D\)-type curves.

\clearpage
\subsection*{AI use}
This article is AI-generated and has not been independently
verified by a human.

\subsection*{Acknowledgements} This work was supported by the grants KU Leuven Methusalem
METH/21/03, FWO G0B3123N and FWO G021127N. LLMs available with a ChatGPT Pro subscription were used.

\par\bigskip{\small\tableofcontents}\clearpage

\section{Projective K3 surfaces over the original parameter}\label{sec:k3}

To prove Theorem~\ref{th:k3} we use the cyclic action twice. First we take the
quotient of a suitable modification to compute the denominators over \(t\). Each new
candidate comes from an exceptional surface. We then find on its smooth locus a
nonzero period with the required character of the stabilizer. The passage from that
locus to the entire orbit of the surface will recover the eigenvalue for the
original generator.

\subsection{Where the initial model fails to have normal crossings}
By Koll\'ar--Nicaise--Xu \cite[Theorem~2 and Notation~15]{KNX}, after a
cyclic extension \(t=s^e\) there is a projective equivariant model
\(Y\) with reduced Cartier fibre \(D=(s=0)\), with \((Y,D)\)
equivariantly divisorial log terminal (dlt) and \(K_Y+D\) relatively semiample. In
particular distinct translates of a component of \(D\) do not meet. Thus at a point
of \(D\) the stabilizer preserves each branch through that point. This will allow us
to choose local equations on which it acts by characters.

We first show that the total space is terminal, so that its singularities are
isolated. For a vertical exceptional divisor \(F\) over \(Y\) the ordinary
discrepancies satisfy
\[
 a(F,Y)=a(F,Y,D)+\ord_F(s).
\]
This is positive when the pair discrepancy is greater than \(-1\).
When it equals \(-1\), the generic centre is in the strict
normal crossings locus of the dlt pair, so the ambient discrepancy
is again positive. Horizontal discrepancies are positive because
the generic fibre is smooth. Thus the singular locus of \(Y\) is a
finite set of closed points.

A second consequence of the choice of model is that all components of \(D\) have a
common order \(\nu\) for the pulled-back volume form. To see this, note that \(D\)
is principal. For sufficiently divisible \(m\), the invertible sheaf
\(\mathcal O_Y(mK_Y)\) is relatively generated, and its module of
sections, identified using \(\omega^m\) on the generic fibre, is a
fractional ideal of \(\C[[s]]\). It has a generator, which therefore
generates the invertible sheaf. It follows that
\(m\divi_Y(\omega)\) is a multiple of \(D\). The common
order \(\nu\) is integral, and \(s^{-\nu}\omega\) generates
the relative dualizing line.

We can now locate all points where the pair fails to have strict normal crossings
(SNC). At a point lying on a single component, adjunction gives a normal Kawamata
log terminal (klt) Gorenstein surface. Its singularities are rational double points,
also called ADE singularities. A triple point is a zero-dimensional log canonical
(lc) centre and is therefore SNC.

Consider instead a point lying on exactly two components. On each component, the
conductor is the curve along which it is glued to the other component. Adjunction
gives a purely log terminal (plt) surface pair with this curve as reduced boundary.
Indeed, a
zero-dimensional lc centre on a component would give a
zero-dimensional lc centre on \(Y\), which at an SNC point
requires three components. The different is the reduced conductor
because \(Y\) is regular outside finitely many closed points.
The log dualizing line of the surface pair is Cartier. In the
cyclic-quotient description of a plt surface pair
\cite[Section~14.1]{KSB}, the character on
a log two-form is the tangent character on the smooth boundary.
Cartierness therefore makes the effective small cyclic group
trivial. Thus each component and the conductor are smooth. Since
\(D\) is Cartier and Cohen--Macaulay, the gluing over the conductor
extends from the punctured spectrum by the \(S_2\) property. The
completed central equation is \(xy=0\), with a coordinate \(z\)
along the double curve. Lift this equation to the flat family over \(s\). The
Hessian in \(x,y\) is invertible, so the parametric Morse lemma moves the critical
section to \(x=y=0\) and leaves the equation in the form
\begin{equation}\label{eq:k3double}
 xy=s^kP(z,s),
\end{equation}
where \(P\) is not divisible by \(s\). Initially \(k=1\), since for \(k>1\) the
total space would be singular along the entire double curve. Further ramification
can increase \(k\). If \(P\) vanishes at the point, Weierstrass preparation makes it
monic in \(z\) up to a unit. Its roots are distinct over the geometric generic point
by smoothness of that fibre.

The normal forms are equivariant. Choose eigen-coordinates on the central branches
and on their conductor, lift by averaging, and use the nondegenerate mixed Hessian
to remove the transverse linear and higher terms equivariantly. Weierstrass
preparation is unique, so its unit can be
absorbed in a transverse coordinate. In \eqref{eq:k3double} the
relative gauge, after removing the inherited power of \(s\), is a
unit times \(d\log x\wedge dz\).

\subsection{How a new denominator arises}
At a singular point on just one component, the deformation of the rational double
point determines the scale of the blowup. We choose the first scale at which a
deformation term survives on the exceptional surface. At a singular point on a
double curve the same choice has an elementary description in terms of the distances
between roots of \(P\).

\paragraph{One component.}
Let \(H\) be the stabilizer of the point. Write the central surface germ as
\(\C^2/\Gamma\) for a finite subgroup \(\Gamma\subset\mathrm{SL}_2(\C)\). The action
of \(H\) lifts on the punctured cover, extends across the origin, and linearizes as
a finite extension of \(\Gamma\). Thus it
preserves the scalar grading of the invariant algebra. Choose
homogeneous eigen-generators \(x_i\) of weights \(w_i>0\), a semi-invariant equation
\(F_0\) of weight \(D_0\), and homogeneous eigen-representatives \(\phi_j\) for a
basis of the Tjurina algebra
\[
  \C[x_1,x_2,x_3]/(F_0,\partial_1F_0,\partial_2F_0,\partial_3F_0).
\]
For the scalar grading one has \(\sum_iw_i-D_0=2\), the weight of the two-form
induced by the area form on \(\C^2\). The Jacobian algebra has top weight \(D_0-4\),
by the regular sequence of partial derivatives. Hence \(d_j=D_0-\deg\phi_j>0\).
Lifting the coordinates equivariantly and working successively modulo powers of
\(s\) gives the formal equation
\[
 F_0(x)+\sum_j b_j(s)\phi_j(x)=0 .
\]
Here \(b_j(0)=0\). At each step multiplication by a unit and a coordinate change
remove the terms in the ideal of \(F_0\) and its derivatives. Averaging chooses the
correction in the required character. At least one \(b_j\) is nonzero, since
otherwise the relative singular locus would persist over \(s\ne0\).

For the substitution \(x_i=s^{rw_i}X_i\), the coefficient of \(\phi_j(X)\) after
dividing by \(s^{rD_0}\) is \(s^{-rd_j}b_j(s)\). We want all such coefficients
regular and at least one nonzero on the new fibre. This determines
\[
             r=\min_{b_j\ne0}\frac{\ord_s b_j}{d_j}>0 .
\]
When a further ramification clears denominators, we use \(s\) for the resulting
parameter and measure all orders in that parameter, updating \(e\) in \(t=s^e\).
Take the weighted blowup with weights \(1,rw_1,rw_2,rw_3\) on \(s,x_1,x_2,x_3\),
respectively. The chart where \(s\) is the distinguished coordinate has special
surface
\[
 F_0(X)+\sum_j\left.(s^{-rd_j}b_j(s))\right|_{s=0}
                   \phi_j(X)=0 .
\]
This is a noncentral fibre of the positively graded semiuniversal ADE family. The
graded Brieskorn--Slodowy description identifies it with the fibre over the Weyl
orbit of a nonzero vector \(a\) in the Cartan space. The remaining singularities
correspond to roots vanishing at \(a\). Their total rank is strictly smaller, since
these roots lie in a proper hyperplane. This is the induction that will terminate
the construction. It only uses the ordinary graded semiuniversal family, so no
choice of simultaneous resolution has to respect the deck group. Indeed the graded
formal comparison of homogeneous miniversal equations is polynomial by positivity of
the weights. See \cite[Section~2.5]{BDW} and \cite[Theorem~1.1]{LNS}.

\paragraph{The order of the form.}
It remains to check the boundary at infinity of this affine surface. On the cyclic
cover of the chart with distinguished coordinate \(x_i\), write
\(s=\rho\sigma\) and \(x_j=\rho^{rw_j}X_j\) with \(X_i=1\).
At \(\sigma=0\) we obtain a smooth slice of the punctured central cone. Its weighted
Euler field is tangent to the cone and transverse to \(X_i=1\). Thus the cover is
regular with SNC boundary \(\rho\sigma=0\) near the intersection. If the
inherited order of the volume form is \(R\), the new order at \(\rho=0\) is
\[
 R+r\Bigl(\sum_i w_i-D_0\Bigr)=R+2r,
\]
while the order at \(\sigma=0\) remains \(R\). Indeed, taking the hypersurface
residue gives the numerator weight \(r\sum_i w_i\) and denominator weight \(rD_0\),
with \(d\log s=d\log\rho+d\log\sigma\). We repeat the construction at the remaining
singularities in the affine chart. Each step uses only the singularity at the new
centre.

\paragraph{Two components.}
In \eqref{eq:k3double} suppose \(d=\deg_z P\ge2\). Centre the Weierstrass roots by
subtracting their average. After Puiseux splitting let \(r\) be the least root
order. On rescaling by \(s^r\) the limiting roots sum to zero and at least one is
nonzero, so there are at least two distinct values. To balance the two sides of the
equation take
\[
 z=s^rZ,\qquad x=s^hX,\qquad y=s^hY,\qquad 2h=k+dr.
\]
We clear denominators as above. The \(s\)-chart contains the noncentral deformation
\(XY=P_{\mathrm{lead}}(Z)\) of the \(A_{d-1}\) singularity, where
\(P_{\mathrm{lead}}\) is the monic polynomial with these limiting roots. The
increment of the
order is \(r\), as one sees by substituting in \(d\log x\wedge dz\) along the fibres. The \(x\)- and \(y\)-charts are smooth
on their cyclic covers near infinity, where one solves for the
opposite variable. On the \(z\)-chart near \(\sigma=0\) the equation becomes
\(XY=\sigma^k u\), with \(u\) a unit restricting to a nonzero constant on
\(\sigma=0\). The diagonal stabilizer action makes \(u\) invariant. Replacing \(Y\)
by \(Y/u\) gives a toric chart with smooth cover
\[
 X=A^k,\qquad Y/u=B^k,qquad \sigma=AB,\qquad s=\rho AB.
\]
The two divisors \(A=0\) and \(B=0\) have their inherited order. The increment \(r\)
occurs only on \(\rho=0\). The group still acts diagonally. In fact, if
\(\chi_X,\chi_\sigma\) are the characters on \(X,\sigma\), lifting a group element
\(g\) amounts to choosing \(\alpha\) with \(\alpha^k=\chi_X(g)\). The action on
\(A,B\) is then multiplication by \(\alpha,\chi_\sigma(g)/\alpha\), respectively.
This is an abelian extension including the cyclic action of the chart.

If \(P\) is a unit the chart is already toroidal. If \(d=1\)
we have the toric equation \(xy=s^kz\). In the coordinates
\(u=\ord x,v=\ord y,w=\ord s\) its cone has inequalities
\(u,v,w\ge0\), \(u+v\ge kw\). Its only rays of positive height \(w\) are \((k,0,1)\)
and \((0,k,1)\). Both have \(z\)-order zero, so both retain the inherited weight.
The cone can be used directly even if it is not simplicial.

Thus only the affine exceptional surfaces described above can introduce new weights.
All subsequent singularities on them are covered by the induction on ADE rank.

\subsection{Computing the denominators on the quotient}
The preceding list of weights was obtained on formal charts after cyclic extensions.
To apply the motivic formula over \(t\), we must realize the modifications on
algebraic neighbourhoods and account for the contributions of their quotients,
including those over nonclosed points.

\paragraph{From a formal equation to an \'etale chart.}
At a closed point requiring a modification, let \(H\) be its stabilizer. Choose an \(H\)-invariant
affine coordinate ring and localize its quotient at the image
of the point. Write \(A\) for the resulting finite algebra
over the local quotient ring \(C\). Its completion over \(C\)
is the completed local ring at the fixed point. The functor on
\(C\)-algebras of \(H\)-equivariant maps from the base change
of \(\Spec A\) to the explicit polynomial chart over
\(\C[[s]]\) commutes with filtered limits in the scheme
variable. Indeed, it is the equalizer imposing finitely many equivariance relations
on finitely presented maps. Artin approximation therefore gives an equivariant map
satisfying the exact equations on a pointed \'etale
neighbourhood of the quotient \cite[Theorem~A.12]{AHR}. Require the map to agree with the formal chart to order at least
two on the source. The map on completions is an isomorphism,
since after composing with the given formal inverse it induces
an isomorphism on cotangent spaces and is an endomorphism of
the same complete Noetherian local ring. The approximated map
is therefore \'etale after shrinking. The approximation concerns the coordinate map. The equations satisfied by its image are unchanged.

\paragraph{Lifting the modification.}
A sufficiently divisible Veronese subalgebra of the local weighted Rees algebra is
generated by finitely many ideals containing powers of the maximal ideal. Hence a
high enough jet of the coordinate map determines these ideals. One sees the same
independence on a cyclic chart. If the distinguished coordinate is changed by a term
of strictly higher weight, its pullback changes by a factor congruent to one along
the exceptional fibre. The root of this factor congruent to one identifies the two
completed cyclic covers.

The two pointed \'etale maps identify the entire exceptional fibre over the closed centre. After
inducing from the stabilizer to the orbit, equivariant charts and
the corresponding quotient charts are Nisnevich at all points of
that fibre. This follows either from the equality on the fibre
over the closed centre or from the fixed-point-reflecting
criterion of Halle--Nicaise \cite[Proposition~5.2.4]{HN}.
The explicit cyclic and toric covers above are regular or toric
over these charts. At each chart the stabilizer preserves the
labelled vertical branches and the finite diagonal quotient
changes the integral lattice while preserving the real cone.

\paragraph{Reading the slope downstairs.}
The quotient over the original base \(\Spec R\) therefore admits Nisnevich toroidal charts, using horizontal rigidification on
the smooth covers as in \cite[proof of Theorem~5.3.1]{HN}.
The diagonal toric charts can equally be used with their
horizontal coordinate boundary. Horizontal rays have height zero.
At a positive-height ray, pullback scales the logarithmic gauge
order and the order of the parameter by the same ramification
index. An upstairs ray with order \(R\) for the gauge and order
\(m\) for \(s\) consequently gives the signed slope \(-R/(em)\).
No subdivision of a cone with different weights is needed.
Away from these finitely many orbits the original equivariant SNC charts
already have this same toroidal descent, all with the common
normalized weight.
Where a further ramification is needed at an unresolved point, we
normalize the base change. Quotienting this normalization by
the additional deck subgroup recovers the old normal model
(finite birational descent). Thus the next extraction changes
the downstairs model only over the unresolved closed orbit.
The already constructed quotient charts and their slopes are
unaffected. This also shows that the finite tree of extractions
can use successive finite extensions. We only need the degree \(e\) of the extension in use at each step.

\paragraph{Assembling the contributions.}
A Nisnevich covering has a section over the generic point of every irreducible
closed subset. The section spreads over a dense open in that subset. Noetherian
induction partitions the special fibre into locally closed
pieces on each of which a chart has such a section, which may be
isolated as the isomorphic branch of the pullback chart.
The relative motivic integrals on those pieces add to the
original series \cite[Proposition~7.2.2]{HN}. Applying the
log-smooth formula \cite[Corollary~7.2.2]{BN} gives a single
denominator presentation in the full equivariant ring.
The inherited candidate is \(-\nu/e\). Each new candidate is \(-q/e\), where \(q\)
is the accumulated order of the form on an affine exceptional surface and \(t=s^e\)
at its extraction. Here the multiplicity over \(s\) is one. Some of these candidates
may cancel. It suffices to detect the phase of each one.

\subsection{From an exceptional surface to the original monodromy}
Consider an affine exceptional surface \(S_a\) as above, and let \(U\) be its smooth
locus. We need a class on \(U\) which both transforms by the character prescribed by
its order \(q\) and survives in the cohomology of the proper generic fibre.

\paragraph{A nonzero local class.}
The form
\(\eta=(s^{-q}\omega)|_U\) is a nonzero constant multiple of
the standard symplectic residue on \(U\). Indeed, the unit in the previous
expression for the form restricts to its value at the centre, since all the
coordinates of the blowup have positive weight. In the graded semiuniversal
description the ratio of the two relative residue generators
is a homogeneous unit of weight zero, hence constant.

The period of this form is nonzero on \(U\). On the minimal
resolution \(\widetilde S_a\), its period class corresponds to
\(a\ne0\) by the Kleinian period isomorphism
\cite[Propositions~6.1 and~7.1]{LNS}. Its integrals on the
exceptional curves vanish. The kernel of restriction to \(U\)
is spanned by the dual classes of those curves, whose
intersection matrix is negative definite. A class in this span pairing to zero with
every exceptional curve must vanish, so the nonzero period class restricts
nontrivially to \(U\). In the double-curve \(A\)-case one can also see the period
directly. The circle in the conic fibre swept over a segment joining two distinct
leading roots gives the integral \(2\pi i\) times their difference, up to orientation.

\paragraph{Survival in the proper family.}
The key point is that \(H_c^2(U,\Q)\longrightarrow H^2(U,\Q)\) is an
isomorphism. A compact truncation has boundary consisting of
the Kleinian links of the omitted rational double points and
the link of the original Kleinian cone at infinity. For the
latter, dilate a large weighted sphere to a fixed sphere.
The equations converge on that sphere to those of the cone,
whose transverse link is unchanged for sufficiently small
perturbations. All boundary links are rational homology
three-spheres, giving the assertion by the boundary exact sequence.

Take the union of the translates of \(U\) in the special fibre
of the proper model at this extraction. On this open the family
is smooth, so the restriction of nearby cycles is constant,
with the action of the original inertia through its deck action.
For the inclusion \(j\) of the union, the maps
\[
 j_!j^*R\psi\Q_\ell\longrightarrow R\psi\Q_\ell
       \longrightarrow Rj_*j^*R\psi\Q_\ell
\]
factor the compact-support-to-ordinary map through
\(H^2(X_{\overline K},\Q_\ell)\) by proper base change.
The composite is an isomorphism by the preceding calculation on each translate and
comparison with Betti cohomology. Thus every character in the target occurs in the
middle group.

\paragraph{The character.}
Let \(\zeta\) be a primitive \(e\)-th root of unity corresponding to the chosen
generator. On \(U\) a stabilizer element \(s\mapsto\zeta^k s\) acts on the class of
\(\eta\) by \(\zeta^{-kq}\), because \(\omega\) is invariant. This is the
restriction of the character sending the generator to \(\zeta^{-q}\). The
representation on the union of translates is induced from the stabilizer, so it
contains that character by Frobenius reciprocity. The comparison used here concerns
the complex algebraic surface \(U\) and its translates. The original K3 surface over
\(\C((t))\) need not be given by convergent series.
Changing the convention for the generator inverts the phase.
The original spectrum is reciprocal by Poincar\'e duality on
\(H^2\), since inertia acts trivially on the Tate twist over
\(\C((t))\). This detects \(\exp(-2\pi i q/e)\) on the original
generic fibre.

It remains to identify the inherited slope. An old divisorial point on the quotient
has logarithmic weight \(1+\nu/e\) in the convention of \cite{HN}, so
\(1-\min(\omega)\geq-\nu/e\).
All the constructed slopes are at most \(-\nu/e\), since the new
increments are positive. As \(1-\min(\omega)\) is a pole by
\cite[Theorem~3.2.3]{HN}, equality follows. Its phase is given by
\cite[Theorem~3.3.3]{HN}.
This proves Theorem~\ref{th:k3}.

\section{From global monodromy to isolated hypersurface germs}\label{sec:local-global}

The proof of Theorem~\ref{th:local-global} starts with the suspension
\(f\mapsto f+uv\). To descend from an anticanonical pencil to \(f\)
we must undo each suspension both on monodromy and on the motivic
zeta function. Thom--Sebastiani handles the monodromy. For the zeta function the
issue is to control the denominators introduced by inversion in a ring with zero
divisors.

\subsection{Inverting a quadratic-pair suspension}
Write \(Z_f(S)=\sum_{m\geq1}c_m S^m\) for the local angular zeta
function, with the normalization \(c_m=[f(\gamma)=\tau^m
\bmod\tau^{m+1}]\LL^{-nm}\) on centred \(m\)-jets in \(\C^n\).
There are two natural jet counts. The coefficient \(c_j\) fixes the leading
coefficient to be one. Write \(A_j\) for the naive class that requires only exact
order \(j\), with the same normalization and the trivial action, and put
\(A(S)=\sum_{j\ge1}A_jS^j\). To pass between them let \(\rho\) be the additive
operation taking a good cyclic-action
quotient and then equipping it with the trivial action. By
Hartmann's quotient theorem \cite{Hartmann}, \(\rho\) is
\(\Z[\LL^{\pm1}]\)-linear and well-defined on
\(\cM_{\C}^{\hat\mu}\) and satisfies \(\rho^2=\rho\). The angular and naive
resolution formulas give
\begin{equation}\label{eq:naive-angular-quotient}
 A(S)=(\LL-1)\rho Z_f(S).
\end{equation}
Indeed, on a fixed stratum the cyclic angular cover quotients to the
stratum, and the unconstrained leading coefficients contribute one
additional copy of \(\Gm\).

\paragraph{Counting the new variables.}
Put \(g=f+uv\). Fix a centred \(m\)-jet \(x\), and solve
\(uv=\tau^m-f(x)\bmod\tau^{m+1}\) with centred \(u,v\). If the
right-hand side has order \(k\le m\), then \(\ord u\) can take
the \(k-1\) values \(1,\ldots,k-1\). For a specified value \(a\)
its leading coefficient is nonzero, its \(m-a\) higher coefficients
are free, and the final \(a\) coefficients of \(v\) are free. The
normalized class per value is \((\LL-1)\LL^{-m}\). If the
right-hand side is zero, the corresponding normalized class is
\((m(\LL-1)+1)\LL^{-m}\), the last term coming from \(u=0\).
The calculation is equivariant. On each order stratum division by the leading coefficient of \(u\) determines the
other coefficients of \(v\) equivariantly.

For the unrestricted order strata of \(f(x)\), the \(\mu_m\)-action
on the centred \(m\)-jets gives the same class as the trivial
action. To see this, partition jet space by the set of its nonzero
coordinates. On each coordinate torus, an integral monomial change
puts source scaling on one \(\Gm\)-factor, with the remaining
coordinates invariant. The order strata are invariant for this
scaling, hence are products with that first factor. The equivariant
affine-bundle relation on that factor gives the asserted equality.
The case with no nonzero coordinates has trivial action.

Let \(B_j=1-\sum_{i<j}A_i\) be the normalized class of order at
least \(j\). When \(\ord f(x)\ge m\), the right-hand side has
order \(m\) except on the angular stratum defining \(c_m\), where it vanishes. The
order-\(k\) contribution counts one copy of \(\LL-1\) for each \(2\le j\le k\),
after rescaling \(S\) by \(\LL\). On the exceptional stratum the difference from the
order-\(m\) count is \(m(\LL-1)+1-(m-1)(\LL-1)=\LL\). Thus the coefficient of
\(S^m\) in \(Z_g(\LL S)\) is
\[
 \LL c_m+(\LL-1)\sum_{j=2}^{m}B_j .
\]
Summing and using \eqref{eq:naive-angular-quotient} yields the identity
\begin{equation}\label{eq:pair-suspension}
 Z_g(\LL S)=
 \LL Z_f(S)+\frac{(\LL-1)S}{(1-S)^2}
       \bigl(S-(\LL-1)\rho Z_f(S)\bigr).
\end{equation}
\paragraph{Inverting the count.}
Move the known term \((\LL-1)S^2/(1-S)^2\) to the left of
\eqref{eq:pair-suspension}. The remaining linear operator on the right acts by
multiplication by \(\LL\) on \(\ker\rho\). On \(\operatorname{im}\rho\) it acts by
multiplication by
\[
 \LL-\frac{(\LL-1)^2 S}{(1-S)^2}
   =\frac{(\LL-S)(1-\LL S)}{(1-S)^2}.
\]
In particular, applying \(\rho\) and \(1-\rho\) to
\eqref{eq:pair-suspension} solves for \(Z_f\) in terms of
\(Z_g(\LL S)\), its projection, and factors at integer slopes.
The projections act coefficientwise and commute with multiplication
by \(\Z[\LL^{\pm1}][S]\). Thus after clearing a specified product of binomial
denominators they act only on the numerator. Inverting the count introduces at most
the factors \(1-S\), \(1-\LL^{-1}S\) and \(1-\LL S\), all of integer slope. The
variable rescaling also translates slopes by an integer. In particular every
nontrivial phase required for \(Z_f\) is already allowed for \(Z_g\).
Thom--Sebastiani \cite{ST} identifies the reduced Milnor-fibre
monodromies for \(f\) and \(g\) with a degree shift of two, since
the reduced monodromy of \(uv\) is trivial.

\subsection{Putting the isolated germ into an anticanonical pencil}
Let \(f\) have an isolated critical point. Finite right determinacy
lets us replace it by a polynomial jet. Determinacy stays bounded as
we add quadratic pairs. Indeed the Jacobian ideal \(J\) of the suspension contains all the added variables and has the original Jacobian
quotient. In particular its Milnor number is \(\mu=\mu(f)\), so
\(\mathfrak m^{\mu+2}\subseteq\mathfrak m^2J\) and the germ is
\((\mu+1)\)-right-determined \cite[Theorem~2.23 and Remark~2.23.1]{GLS}.
Choose enough pairs that the number \(N\) of variables is at least
\(\max(3,\mu+2)\), and let \(g\) be the resulting polynomial. In \(\PP^N\),
prescribe the determining jet at \(p=[1:0:\cdots:0]\) on a form \(F_0\) of degree
\(N+1\). Forms of that degree vanishing to order \(\mu+2\) at \(p\) have no base
point off \(p\). Thus a general such
\(F_0\) is smooth off \(p\) by Bertini and has precisely the desired
analytic germ at \(p\). The pencil
\[
 F_0-tX_0^{N+1}=0
\]
has regular total space along its special fibre, including at \(p\),
where the \(t\)-derivative is a unit. Near \(p\) its parameter
map is right equivalent to \(g\). In particular the relative
critical locus near \(p\) has only the isolated point in the
special fibre. By properness the generic fibre is smooth. Adjunction
makes this a projective Calabi--Yau degeneration with a relative
volume generator \(\omega\).

\paragraph{The local contribution to the pencil.}
For a resolution of the parameter map at \(p\), let \(N_i\) be
the parameter order and \(\nu_i\) its usual local angular-zeta
discrepancy weight. The logarithmic relative gauge order in
\eqref{eq:snc} is \(\nu_i-N_i\). This follows by wedging the
relative form with \(dt\) and then dividing by \(t\). The wedge
with \(dt\) is a volume generator on the regular total space.
The global formula split over \(p\) and its complement therefore gives
\begin{equation}\label{eq:global-local-signed}
 Z_{X,\omega}(T)= [X_0\setminus\{p\}]\frac{T}{1-T}+Z_g(\LL T).
\end{equation}
The terms centred at \(p\) use the same angular covers in both formulas. See
\cite[Section~8.1]{BN} for the relative equivariant identity.
For \(\lambda\ne1\) the \(\lambda\)-nearby cycles are supported at
\(p\), where they are the corresponding reduced Milnor-fibre
cohomology. Proper base change identifies their hypercohomology
with the \(\lambda\)-part of the global nearby cohomology. Hence,
if global monodromy holds for this pencil, subtracting the first
term of \eqref{eq:global-local-signed} gives an allowed denominator
presentation for \(Z_g\), since the extra factor has integer
slope. Equation \eqref{eq:pair-suspension} descends this
presentation through every quadratic pair. Integer slopes already
have the eigenvalue \(1\) on ordinary Milnor-fibre cohomology.
This proves the assertion over the original parameter, in the
full equivariant ring.

\section{How an equal-weight curve removes one denominator factor}\label{sec:order}

For Theorem~\ref{th:order}, first suppose the model and form come from a family over
a smooth algebraic curve near \(t=0\). Write \(b_i=\nu_i/N_i\), \(b_{\min}=\min
b_i\), and fix \(\beta>b_{\min}\). By \cite[Theorem~5.4]{NXpoles}, no \(n+1\)
branches of weight \(\beta\) meet. Thus the only terms in \eqref{eq:snc} that might
still require \(n\) factors of slope \(-\beta\) come from an intersection of \(n\)
such branches, or from points where one more branch of a different weight meets that
intersection. We will group precisely these terms.

\subsection{The geometry that forces cancellation}
Let \(W\) be a connected component of this \(n\)-fold intersection. It is a smooth
proper curve. An \emph{end} of \(W\) is a point where an extra component \(E_j\)
meets \(W\). We count different points on the same component separately. Put
\[
 g=\gcd_{i:\,W\subset E_i}N_i,\qquad
 \delta_j=\nu_j-\beta N_j,\qquad
 e_j=g/\gcd(g,N_j).
\]
Then \(\beta g\) is integral. An end is \emph{lower} if \(\delta_j<0\) and
\emph{higher} if \(\delta_j>0\). Let \(p:\overline{\widetilde W}\to W\) be the
smooth projective compactification of the angular cover of the open curve. The local
ramification index at end \(j\) is \(e_j\). The signs and sizes of the \(\delta_j\),
together with this ramification, will determine the sum of the terms over \(W\).

\begin{lemma}[The ends of an equal-weight curve]\label{lem:ends}
There is exactly one lower end, say \(j=-\), with \(\delta_-=-a<0\). There are
\(r=\gcd(g,N_-)\) connected components of \(\overline{\widetilde W}\), each a
projective line. Exactly one of the following holds.
\begin{enumerate}
\item The cover is split, \(a=1\), and all higher ends have \(\delta_j=1\).
\item There is one higher end \(j=+\) with \(\delta_+=a\) which is ramified or has
\(\delta_+\ne1\). All other higher ends are unramified with \(\delta_j=1\). If the
cover is not split, \(+\) and \(-\) are the only ramification points, fully ramified
on each connected component.
\end{enumerate}
\end{lemma}

\begin{proof}
We follow \(W\) until it contracts. There are two issues. We must know which ends
still meet \(W\) at that stage, and we must retain information about the ends lost
earlier. The first is a question about incidences of strata. The second will be
answered by comparing residues on the angular cover.

\smallskip\noindent\emph{Step 1. The unique lower end.}
Run the relative log minimal model program (MMP) with scaling for the full reduced
central boundary \(\Delta\), as in the proof of \cite[Theorem~5.6]{NXpoles}. Write
\(A\) for the reduced sum of the branches of weight at most \(\beta\), and
\(B=\Delta-A\). To distinguish lower from higher ends, decrease only the
coefficients of \(B\). At every step at which a weight-\(\beta\) cell is still
present one can apply \cite[Theorem~19]{dFKX} also to the pair
\[
 (Y,\Delta'),\qquad \Delta'=A+(1-\varepsilon)B,\qquad 0<\varepsilon\ll 1.
\]
We call this the threshold pair. Choose a contracted curve through a general point
of any contracted lc centre of this pair. The divisor \(K_Y+\Delta'-\beta Y_0\) is
represented by \(D_+-D_-\), with \(D_+\) effective on strictly higher branches and
\(D_-\) effective on strictly lower branches. It has negative degree on that curve.
Since \(D_+\) misses its general point, \(D_-\) has positive intersection with the
extremal ray. Hence some strictly lower component \(D_0\) has positive intersection
with that ray. Here the step remains negative for \(K_Y+\Delta'\) for sufficiently
small \(\varepsilon\), and there are only finitely many steps. Fix such an
\(\varepsilon<\min(1/g,1/2)\).

The full pair controls changes in all incidences by \cite[Lemma~16 and
Theorem~19]{dFKX}. In the threshold pair, only the lower ends of \(W\) remain lc
centres. The distinction allows us to count them.

At the step where \(W\) disappears, the collapse for the threshold pair matches
\(W\) with \(W\cap D_0\). Indeed \(W\) is not contained in any strictly lower
component, so in the terminology of the collapse it is the link member of the pair.
Case~2 of the proof of \cite[Theorem~19]{dFKX} says that \(W\cap D_0\) is
irreducible and dominates the image of \(W\). As the intersection is a point, \(W\)
contracts to a point. Before this step its transforms are all the same normal proper
curve, since the maps of surviving strata are birational.

Could a second lower end have disappeared sooner? Its cell is maximal in the
threshold complex. Its only strictly lower vertex is the extra component meeting
\(W\) there. Thus removing the cell would have paired it with \(W\), removing \(W\)
at the same time. This proves uniqueness of the lower end. For the full complex,
\cite[Lemma~16]{dFKX} preserves the original incidences of surviving cells at each
step. A surviving endpoint is a zero-dimensional lc centre of the full dlt pair,
hence SNC. At the position of a higher end whose cell has disappeared while \(W\)
survives, only the components containing \(W\) remain.

\smallskip\noindent\emph{Step 2. The angular cover.}
Work just before the contraction of \(W\), when \((K_Y+\Delta')\cdot W<0\).
Normalize the base change \(t=s^g\). The log-crepant pullback of \(\Delta'\) has
coefficients \(1\) over \(A\) and \(1-e\varepsilon\) over higher branches of
ramification \(e\leq g\), hence is effective and log canonical.

The reason for the exponent \(g\) is that the normalized base change separates the
angular cover at the generic point of \(W\). A projective toric subdivision of the
normal crossing chart there gives an \(n\)-fold stratum for each connected angular
component. Its closure on a crepant dlt modification is the corresponding component
of \(\overline{\widetilde W}\). Indeed, extend the local toric subdivision by blowup
ideals and take a log resolution with this restriction. In the relative MMP giving a
crepant dlt modification the discrepancy divisor is effective and supported away
from the prescribed crepant toric open, so this open is unchanged. Normality of dlt
centres and properness identify the resulting curves with the normalized
compactifications of the original generic covers.

We compare the boundary divisors on the two curves given by log adjunction, called
the differents. Choose \(l>0\) sufficiently divisible that multiplication by \(l\)
makes the log divisors Cartier and \(l\beta\in\Z\). The section that removes the
common weight is
\[
 t^{-l\beta}(\omega\wedge d\log t)^{\otimes l}.
\]
It is generically a unit along \(W\) and has a nonzero plurilog residue. On the
cyclic base change this residue pulls back up to a nonzero constant. Indeed the
change of logarithmic basis in a toroidal chart has constant determinant and the
extra horizontal differentials wedge to zero in the residue. Adjunction and the
formula for a pullback differential on a curve therefore give
\begin{equation}\label{eq:different}
 \Diff_{\rm up}=p^*\Diff_{\rm down}-\operatorname{Ram}_p.
\end{equation}
Over the lower end all boundary coefficients are one. Formula~\eqref{eq:different}
gives coefficient \(e-(e-1)=1\) at each point above it. On each component upstairs
the adjunction degree is negative, being the degree of the finite pullback of
\((K_Y+\Delta')|_W\). The different is effective. Hence the component is rational
and contains exactly one point above the lower end. Counting the points of this
fibre gives \(r=g/e_-=\gcd(g,N_-)\). In particular \(W\) is rational as well. If the
cover is nonsplit, a connected component maps to \(W\) as a nontrivial cyclic cover
of \(\PP^1\) by \(\PP^1\). A faithful cyclic action on \(\PP^1\) has two fixed
points and is free elsewhere. One ramification point lies over the lower end and the
other over a higher end.

\smallskip\noindent\emph{Step 3. Recovering the gaps at the higher ends.}
Compute the ordinary order of the shifted log residue on the original SNC chart,
dividing by \(l\) for the \(l\)-fold power. At a higher end the factor of order
\(\delta_j\) is accompanied by \(d\log z\) in a parameter \(z\) on the curve.
Pullback to the angular cover gives order \(e_j\delta_j-1\). This is nonnegative,
since \(e_j\delta_j\) is a positive integer by \(\beta g\in\Z\). At an unramified
end \(\delta_j\) itself is a positive integer.

If a higher end has disappeared during the MMP, the local shifted log section is now
a unit for the full reduced pair, since every remaining branch there has weight
\(\beta\). Its residue has no positive order by effectivity of the different.
Comparing the two calculations of the same residue gives \(e_j\delta_j=1\). Hence an
unramified end of gap greater than one must survive. If the ramified higher end
disappears, formula~\eqref{eq:different} gives a downstairs coefficient
\(1-1/e_j\geq1/2\) in the different. Here the full and threshold pairs agree.

On \(W\simeq\PP^1\) the threshold different has degree strictly less than two. The
lower end contributes one and every higher end still present contributes
\(1-\varepsilon\), so at most one higher end survives. In the nonsplit case, either
the ramified higher end survives or its contribution of at least \(1/2\) rules out
any surviving higher end. Consequently all higher ends except possibly one are
unramified with gap one.

Finally log adjunction on the original model gives
\begin{equation}\label{eq:sumdelta}
 \sum_{\text{ends }j}\delta_j=\#\{\text{ends}\}-2 .
\end{equation}
Indeed, the ordinary canonical divisor on \(W\) is obtained from the shifted log
canonical class by subtracting each end once. If \(+\) is the ramified end or an
unramified higher end of gap greater than one, subtracting the contributions of all
other higher ends in \eqref{eq:sumdelta} gives \(\delta_+=a\). If no such end
exists, the same equation gives \(a=1\).
\end{proof}

\subsection{The cancellation in the equivariant ring}
To remove one of the \(n\) factors, it suffices to show that the coefficient of
their product lies in the ideal generated by those factors after clearing the other
denominators. Write \(X_i=\LL^{-\nu_i}T^{N_i}\), \(P_i=X_i/(1-X_i)\), and let
\(I_W=(1-X_i:\,W\subset E_i,\ b_i=\beta)\). In the raw polynomial ring
\[
 I_W=(1-Y),\qquad Y=\LL^{-\beta g}T^g ,
\]
by the integral Euclidean identities for \(1-Y^d\), where the \(d=N_i/g\) have gcd
one. The contributions from \(W\) and its endpoints in \eqref{eq:snc} have common
factor \((\LL-1)^{n-1}\prod_{i:\, W\subset E_i}P_i\). Their remaining bracket is
\begin{equation}\label{eq:curvebracket}
 [\overline{\widetilde W}]
    +\sum_j[\mu_{\gcd(g,N_j)}]\big((\LL-1)P_j-1\big).
\end{equation}
Here each boundary fibre is its actual equivariant cyclic permutation set. A
projective-line component of \(\overline{\widetilde W}\) has a fixed point for its
cyclic stabilizer. The complement is an affine line with linear action. Inducing
over the \(r\)-element cyclic set gives
\([\overline{\widetilde W}]=(1+\LL)[\mu_r]\).

For an unramified higher end of gap one, the numerator of
\[
 (\LL-1)P_j-1=\frac{\LL X_j-1}{1-X_j}
\]
is zero modulo \(I_W\), since \(g\mid N_j\). In the second case of
Lemma~\ref{lem:ends}, the compact class and the two exceptional end terms combine to
\begin{equation}\label{eq:recip}
 [\mu_r](\LL-1)\frac{1-X_-X_+}{(1-X_-)(1-X_+)}.
\end{equation}
Restricting the principal fibre \(\sum N_iE_i\) to \(W\) and taking degrees gives
\(N_-+N_+\equiv0\pmod g\), since all other multiplicities in this relation are
divisible by \(g\). Together with \(\delta_-+\delta_+=0\) this gives
\(X_-X_+=Y^{(N_-+N_+)/g}\), as needed. In the split case without an exceptional
higher end, the compact and lower terms give \([\mu_g](\LL-X_-)/(1-X_-)\), whose
numerator belongs to \(I_W\) since \(a=1\).

Thus \eqref{eq:curvebracket} can be written \(R_W/D_W\) with \(R_W\in I_W\). We may
take \(D_W\) to use only one binomial for each slope different from \(-\beta\), by
replacing binomials at the same slope by a common multiple. Writing
\(R_W=\sum_{i:\,W\subset E_i}(1-X_i)R_i\) cancels one factor of slope \(-\beta\) in
each summand. All identities hold in the raw ring.

The argument works simultaneously at all nonminimum weights. Indeed, an SNC stratum
cannot have \(n\) branches of each of two different weights, since \(2n>n+1\) for
\(n\geq2\). The groupings of strata just used are therefore disjoint. Taking common
multiples at the individual slopes proves the simultaneous bound.

For a formal projective model, the approximation in \cite[Lemma~5.3]{NXpoles}
preserves the scheme fibre and the numerical weights. In particular it preserves the
angular covers of the curves and the endpoint data. One can also compare the two
series by Theorem~\ref{th:fibre}, proved independently below. This proves
Theorem~\ref{th:order} over \(\C((t))\).

\section{Sufficiently divisible L\^e--Yomdin gaps}\label{sec:ly}

The divisibility assumption in Theorem~\ref{th:ly} connects two calculations. After
the first blowup, a resolution of the projective tangent cone places the new
candidate phases among the roots of unity of order dividing \(m+b\). At the singular
points of the projective tangent cone, the same divisibility makes the local
contributions to each relevant eigenspace add with one sign.

We use \emph{ordinary rate} for the quotient \(A/N\) of the log discrepancy by the
order of the function. To convert it to our signed slope, let \(\eta\) be a nowhere
vanishing form on a regular total space and use \(\eta/df\) on the fibres. For
numerical data \((N,A)\) the logarithmic relative order is
\begin{equation}\label{eq:shiftone}
 \nu=A-N.
\end{equation}
Indeed \((\eta/df)\wedge d\log f=\eta/f\) up to sign, so the signed slope is
\(1-A/N\). The reduced central fibre is normal by Serre's criterion, since it is a
hypersurface of dimension at least two with isolated singularities. Being connected,
it is irreducible. Thus there is just one vertical order to remove from the given
volume form, after which it differs locally from the model form by a unit. We
suppress the resulting common integral shift.

\paragraph{Quadratic tangent cones.}
When \(m=2\), the radial character predicted by the first blowup can have
multiplicity zero. We avoid that extra candidate by putting the germ in diagonal
form. The projective quadric is smooth or has a single vertex of corank one. In the
first case \(f\) is a nondegenerate quadratic form in analytic coordinates. In the
second the analytic splitting lemma gives \(f=x_1^2+\cdots+x_n^2+y^{m+b}\). Indeed
the first higher term is nonzero on the Hessian kernel, and completing the squares
changes only higher orders there.

For these diagonal equations the Newton calculation below needs only the compact
facet and horizontal coordinate rays, in addition to the strict transform of rate
one. The compact facet gives rate \((n+1)/2\) in the first case and \(n/2+1/(m+b)\)
in the second. Its phase occurs in middle Milnor cohomology by Thom--Sebastiani for
sums of pure powers \cite{ST}, taking the product of the first nonconstant
one-variable characters. The strict transform has phase one. We assume \(m\geq3\)
from now on.

\subsection{Denominator slopes in the original parameter}

Blow up an isolated singular point of the central fibre. Denote the radial parameter
by \(\rho\). Away from \(\operatorname{Sing} B\), the strict transform of the
central divisor is smooth and transverse to the radial divisor. This gives ordinary
rates \(1\) and \((n+1)/m\), before the shift \eqref{eq:shiftone}.

At \(p\in\operatorname{Sing} B\) the chart is
\begin{equation}\label{eq:lychart}
 f=\rho^m\bigl(Q(x)+\rho^b U(x,\rho)\bigr),\qquad
 \eta=\rho^n\cdot\text{unit}\cdot d\rho\wedge dx_1\wedge\cdots\wedge dx_n
\end{equation}
with \(U\) a unit, where \(Q=0\) defines \(B\) at \(p\). Changing \(\rho\) to \(\rho
U^{1/b}\) makes \(f\) a unit times the exact separated expression
\(\rho^m(Q+\rho^b)\).

On jets centred at \(p\), multiplying a function by a unit changes its angular
condition only by the value of the unit at \(p\), a nonzero constant. Source
rotation by a suitable constant root gives equivariant isomorphisms of its angular
jet loci. It leaves all volume orders unchanged. For nearby monodromy one can also
replace \(f\) by this contact-equivalent germ. The local divisor complement, with
its total linking-number map to \(\Z\), determines the Milnor fibration up to fibre
homotopy and preserves the original generator. Thus we use the separated form for
both calculations.

Take a log resolution \(h\) of \(Q\), with numerical data \((M_i,A_i)\) for \(Q\),
including the strict transform. It can be chosen to be an isomorphism away from the
isolated singular point. After product with the \(\rho\)-line, at a stratum with
branches \(i\in J\) one has the binomial
\[
 \rho^m\Bigl(u\,\prod_{i\in J} y_i^{M_i}+\rho^b\Bigr),
\]
where \(u\) is a unit. All finite angular equations retain that unit. On the
nonnegative lattice cone of orders \((p,k_i)=(\ord\rho,\ord y_i)\), the two domains
of the support function are separated by \(\sum_i M_i k_i=bp\). The orders for the
function and the ordinary discrepancy are
\[
 N=mp+\min\Bigl(\sum_i M_i k_i,bp\Bigr),
 \qquad A=(n+1)p+\sum_i A_i k_i .
\]
The radial ray has \(p>0\) and \(k_i=0\) for each \(i\). The horizontal rays have
\(p=0\), hence \(N=0\). Every other ray is obtained by imposing equality of the
orders of \(\rho^b\) and one \(y_i^{M_i}\). On the torus of the equality locus the
equation of the strict transform is a character equal to a nonzero constant. On each
component it is given by a primitive character after an unramified choice of
component. The torus derivative is therefore surjective in characteristic zero. In
particular the strict transform is smooth and transverse to these strata, and gives
only rate \(A/N=1\).

We explain why these rays suffice for the equivariant calculation \cite{DL}.
Triangulate each cone into half-open simplicial cones with the existing rays. The
lattice sum on each is obtained from a finite fundamental parallelepiped and
geometric series in the ray directions. The angular coefficients are constant on the
requisite congruence classes of lattice points. Indeed, a monomial coordinate change
on the leading tori expresses the two leading functions \(f\) and \(u\prod
y_i^{M_i}/\rho^b\) in terms of characters, and the free torus directions contribute
equivariant affine-line complements. A congruence condition multiplies the ray data
by a positive integer and preserves their ratio.

When equal-order leading terms cancel, the nonzero torus derivative solves for the
next coefficient. The additional order of contact is then a smooth strict-transform
direction. Equivalently one can use the log-smooth integration formula \cite{BN} or
the binomial formula in \cite[Sections~5 and~7]{AGGL}. Here the Jacobian of \(h\)
enters through the \(A_i\) by motivic change of variables for the proper birational
ambient modification. The modification can change the nearby fibre over \(x=0\). We
will account for that change in the monodromy calculation.

It follows that in the localization in the Tate factors \(1-\LL^j\), the ordinary rates are among
\begin{equation}\label{eq:lyslopes}
 1,\qquad \frac{n+1}{m},\qquad
 \frac{n+1+b A_i/M_i}{m+b}.
\end{equation}
The last rate comes from \(k_i/p=b/M_i\). Only the horizontal rays require the extra
factors \(1-\LL^j\). To return to the raw ring, we must handle the possibility that
localization kills a nonzero coefficient. The next lemma shows that all such
contributions can be confined to phase one.

\begin{lemma}[Removing Tate localization]\label{lem:tate}
Suppose an element of the raw binomial localization has, after inverting all
\(1-\LL^j\) for \(j>0\), a presentation with a set \(S\) of signed slopes. In the
raw binomial localization it has a presentation with slopes in \(S\cup\{0\}\).
\end{lemma}
\begin{proof}
The issue is the polynomial remainder after clearing the desired denominators.
Multiply the given element by a raw product \(C(T)\) of the allowed binomials.
Include the factors of slopes in \(S\) from its original presentation and all
factors needed to clear the localized denominator. The product then has a raw
presentation \(P(T)/D(T)\) with only disallowed slopes in \(D\), and becomes a
polynomial after Tate localization.

Every binomial has a unit as leading coefficient. Division by \(D\) gives a
polynomial quotient and a polynomial remainder \(R\) of degree \(<\deg D\). In the
Tate localization, \(R=0\), since \(R/D\) is a polynomial there. A finite product of
Tate factors kills the coefficients of \(R\). Hence some \((1-\LL^k)^e\) kills them
all.

For each nonzero disallowed slope enlarge the period of its denominator factors
until it has the form \(B=1-\LL^aT^M\) with \(a\in k\Z\), consolidating repetitions
as a power \(B^d\). The resulting numerator still has coefficients killed by
\((1-\LL^k)^e\). Put \(B'=1-T^M\). Since \(B'-B\) is a multiple of \(1-\LL^k\), the
binomial expansion shows
\[
 (B')^{d+e-1}R\in B^d\,\cM_\C^{\hat\mu}[T].
\]
The same argument applies to the enlarged numerator and to all factors successively,
or by expanding the product of these powers. Every term either contains the required
denominator powers or kills the numerator. Thus the remainder fraction can be
presented with only slope-zero binomials. Factors already at zero need not be
changed. All identities are in the raw ring.
\end{proof}

It now suffices to realize the phases from \eqref{eq:lyslopes}, with the shift
\eqref{eq:shiftone}. The only possible extra phase is one, already present on \(H^0\).

\subsection{Nearby characters}

Let \(q=m+b\), and let \(V_Q=\widetilde H^{\,n-1}(F_Q;\C)\) be the reduced Milnor
cohomology of \(Q\). For any phase \(\lambda\), let \(\chi_\lambda\) denote the
Euler characteristic of its generalized eigenspace. At a marked point
\(p\in\operatorname{Sing}B\) the exact separated chart gives
\begin{equation}\label{eq:lyeuler}
 \chi_\lambda\bigl(F_{\rho^m(Q+\rho^b),p}\bigr)
   =(-1)^n\sum_{\mu^b=\lambda^q}\dim(V_Q)_\mu .
\end{equation}
Here the Milnor fibre is at the marked point \((x,\rho)=(0,0)\), and no base change of \(t\) is made.

\paragraph{The correction from the product resolution.}
First compute upstairs. Over the open log stratum \(E_J^\circ\) above \(x=0\), apply
the Newton monodromy-zeta formula \cite{Var} to the binomial in the normal variables
and in \(\rho\). The pure \(\rho\)-monomial contributes the regular \(q\)-cycle in
Euler degree. A further contribution is possible precisely when \(|J|=1\). In that
case the Newton segment has lattice length \(g_i=\gcd(b,M_i)\) and primitive lattice
distance \(qM_i/g_i\), and contributes with a minus sign.

Indeed, setting any normal variable in the product to zero leaves only \(\rho^q\),
whereas in the full coordinate space of dimension \(|J|+1>2\) a segment cannot be a
facet. The unit \(u\) has no effect on these characterwise Euler numbers. The Euler
characteristic of the resulting local system over a stratum is its rank times the
Euler characteristic of the stratum.

The power-map count
\[
 \#\{\mu:\mu^{M_i}=1,\ \mu^b=\lambda^q\}
      =g_i\,\mathbf 1_{\lambda^{qM_i/g_i}=1}
\]
and A'Campo's formula \cite{AC} show that the contribution on the product resolution equals
\[
 \chi(h^{-1}(0))\,\mathbf 1_{\lambda^q=1}
       -\sum_{\mu^b=\lambda^q}\chi_\mu(F_Q).
\]
On the nearby fibre of the separated chart the product resolution only changes the
\(q\) points \(x=0,\ \rho^q=t\). It replaces each such point by \(h^{-1}(0)\), and
the points are permuted by a single \(q\)-cycle. Subtract
\((\chi(h^{-1}(0))-1)\mathbf 1_{\lambda^q=1}\). Since \(Q\) is isolated, its reduced
Milnor cohomology is in degree \(n-1\) \cite{Milnor}. The constant part of
\(\chi_\mu(F_Q)\) cancels the last remaining \(q\)-cycle term. This gives
\eqref{eq:lyeuler}.

\paragraph{Which characters occur?}
Return to the first blowup of the original germ \(f\). The radial open \(\PP^n\setminus B\) gives
\(\chi(\PP^n\setminus B)\mathbf 1_{\lambda^m=1}\).
Over the smooth locus of \(B\) the multiplicity-one strict transform meets the
radial divisor, so only phase \(1\) occurs. The marked charts give
\eqref{eq:lyeuler}, by proper nearby base change. A L\^e--Yomdin germ is isolated
under the stated assumptions (see \cite[Section 7]{AGGL}). Alternatively the unit
term in \eqref{eq:lychart} gives the isolated L\^e--Yomdin condition on the strict
transform. For \(\lambda\ne1\) the resulting Euler characteristic is consequently
\((-1)^n\dim H^n(F_f)_\lambda\).

The divisibility of the gap enters here. The integer \(b\) clears the orders of all
eigenvalues of \(Q\), by A'Campo and the concentration of its Milnor cohomology. If
\(\lambda^q=1\) and \(\lambda^m\ne1\), then the dimension is \(\sum_p\dim V_{Q_p}\),
positive when there is a marked point. If \(\lambda^m=1\), then \(\lambda^q=1\)
because \(m\mid b\). In this case the dimension for a nonunit phase is
\begin{align*}
 (-1)^n\chi(\PP^n\setminus B)+\sum_p\dim V_{Q_p}
   &=(-1)^n\chi(\PP^n\setminus B_{\rm sm})\\
   &=\frac{(m-1)^{n+1}+(-1)^n}{m}.
\end{align*}
Here \(B_{\rm sm}\) means a \emph{smooth degree-\(m\) deformation} of \(B\). The
first equality replaces each singular point by its Milnor fibre, and the second
follows by adjunction and the Euler class of a smooth degree-\(m\) hypersurface. It
is positive in the range \(m\geq3\) under consideration.

Each shifted rate in \eqref{eq:lyslopes} has phase of order dividing \(q\), by
divisibility of \(b\) by the \(M_i\). When there are no marked points there are no
shifted rates. The radial phase has order dividing \(m\), and phase \(1\) is always
an eigenvalue on \(H^0\).

Finally, in the proper degeneration all nonunit nearby cycles are supported at the
isolated singular points of the central fibre. The nonunit complex is a direct sum
over those points in degree \(n\), and its global cohomology contains the local
eigenspaces computed above. This proves Theorem~\ref{th:ly}, in the original
parameter throughout.

\section{Reconstruction from a regular scheme fibre}\label{sec:fibre}

The formula \eqref{eq:snc} appears to use two pieces of information from the total
space, the unit in a local equation for \(t\) and the orders of the volume form. We
show that both can be recovered, up to harmless choices, from the scheme-theoretic
fibre \(F=\cX_0\). Write \(F_{\mathrm{red}}\) for its reduction.

\subsection{The angular covers}
The scheme \(F\) records each reduced irreducible component \(E_i\), the generic
length \(N_i\) on it, and every intersection and boundary incidence. Fix a connected
component \(W\) of an intersection of the \(E_i\) for \(i\in I\). Put \(g=\gcd_{i\in
I}N_i\). When \(g=1\) there is no cover to reconstruct.

The crucial observation is that every branch involved in a nontrivial angular cover
is nonreduced in \(F\). Indeed if \(g>1\), then \(N_i\geq2\) for each \(i\in I\).
Write \(\mathcal I_i\subset\mathcal O_\cX\) for the invertible ideal of \(E_i\) and
\(\mathcal J_i\) for its image in \(\mathcal O_F\). Since \(t\in\mathcal I_i^2\), we
have
\[
  \mathcal J_i/\mathcal J_i^2
  \simeq\mathcal I_i/(\mathcal I_i^2+(t))
  =\mathcal I_i/\mathcal I_i^2 .
\]
Thus the conormal lines of the relevant branches, restricted to \(W\), are intrinsic
to \(F\). Locally \(t=u\prod_i y_i^{N_i}\). Removing the factors for \(i\in I\) and
restricting to \(W\) yields a section of
\(\bigotimes_{i\in I}(\mathcal I_i|_W)^{N_i}\).
Its divisor is the sum of the boundary prime divisors \(D_j\) on \(W\) with
coefficients \(N_j\), \(j\notin I\), read from the fibre. On the proper connected
reduced variety \(W\), two sections of this same line with this same divisor differ
by a nonzero constant. The angular cover on the complement of the boundary is the
\(g\)-th root cover of this section in the line
\(\bigotimes_{i\in I}(\mathcal I_i|_W)^{N_i/g}\), with the standard choice of
inverse action if one uses the inverse root equation. Multiplying the section by a
constant gives a \(\mu_g\)-equivariantly isomorphic cover, by multiplying a root by
a chosen root of the constant. This identifies all the classes in \eqref{eq:snc}.

\subsection{The weights and their integral normalization}
We first recover the weights up to a common \emph{rational} shift by adjunction. The
remaining integrality question will require the gluing of line bundles across the
reduced fibre.

Write \(\divi(\omega)=\sum_i d_iE_i\) as a rational section of the ordinary relative
canonical line, so \(\nu_i=d_i+1-N_i\). The normal line of \(E_i\) restricted to
\(E_i\) is determined rationally by the relation
\[
 N_i E_i|_{E_i}=-\sum_{j\ne i}N_j E_j|_{E_i}.
\]
The right hand side is intrinsic to \(F\). Adjunction gives
\(K_{\cX/R}|_{E_i}=K_{E_i}-E_i|_{E_i}\).
Corresponding branches in two models with the same fibre therefore have \(D|_{E_i}\sim_{\Q}0\) for
\(D=\sum_i(d'_i-d_i)E_i\), regarded as a \(\Q\)-Cartier divisor on the first model.
Let \(c=\min_i(d'_i-d_i)/N_i\). If \(D-cF\) is not zero, it is effective, and there
is a component of coefficient zero meeting one of positive coefficient. Indeed
connectedness of the special fibre follows from properness and geometric
connectedness of the generic fibre. Its restriction to the former component is
effective and nonzero, but rationally linearly equivalent to zero. This is
impossible on a proper integral variety. Hence \(D=cF\).

If \(\gcd_i N_i=1\), integrality of all \(d'_i-d_i\) implies \(c\in\Z\). Otherwise
all \(N_i\geq2\). We now use the extra information in the thickening. The line
\(\mathcal I_i|_{F_{\mathrm{red}}}\), including its gluing between different
components, is determined by the image ideal of \(E_i\) in \(F\). To see this,
choose generators of the image ideal locally and lift to branch equations in
\(\cX\). On overlaps the change of generator is determined modulo the annihilator of
the branch equation in \(\mathcal O_F\), generated locally by \(t/y_i\). This
annihilator vanishes on \(F_{\mathrm{red}}\) because all multiplicities are at least
two. Thus the transition units on \(F_{\mathrm{red}}\) are intrinsic. The ordinary
relative canonical line also restricts intrinsically. By dualizing base change it is
\(\omega_F|_{F_{\mathrm{red}}}\). Comparing its two descriptions shows
\[
 \mathcal O_{\cX}(cF)|_{F_{\mathrm{red}}}\simeq\mathcal O_{F_{\mathrm{red}}}.
\]
The line \(\mathcal O_{\cX}(cF)\) is Cartier and torsion. Any torsion line on
\(\cX\) trivial on \(F_{\mathrm{red}}\) is trivial. To see this, choose a torsion
trivialization and take the associated finite \'etale Kummer torsor. Its restriction
is trivial because the global units on the proper connected reduced fibre are
\(\C^\times\), which is divisible. The restriction functor on finite \'etale covers
of a proper scheme over a complete henselian base is an equivalence with that on the
special fibre, unchanged by passing to its reduction \cite{SGA1}. This trivializes
the torsion line. Therefore \(cF\) is principal, and a rational function with this
divisor restricts to a global unit on the proper geometrically connected generic
fibre. It is an element of \(K^\times\), so \(c\) is integral. This aligns all the
weights by a single power of \(t\), and proves Theorem~\ref{th:fibre}.

\section{Two double octics with different motivic poles}\label{sec:double}

Theorem~\ref{th:fibre} uses the full scheme structure of the fibre on a regular
model. To prove Theorem~\ref{th:test}, we construct two smoothings whose numerical
data agree, but whose exceptional quadrics have different monodromy along the
singular curve. This monodromy exchanges the two rulings of the compactified
quadric. The difference is visible in the Hodge polynomial even though the Euler
characteristics coincide.

\subsection{Changing the square-root cover along a curve}
Choose smooth transverse quartics \(G,F\) in \(\PP^3\), and put \(S=(G=F=0)\). Thus
\(S\) has genus \(33\) and \(K_S=\mathcal O_S(4)\). Choose a nontrivial
\(\epsilon\in\operatorname{Pic}^0(S)[2]\). General sections
\[
 \alpha\in H^0(S,K_S),\qquad \alpha_\epsilon\in H^0(S,K_S\otimes\epsilon)
\]
have simple zeros. The second system is base-point-free. A base point \(p\) would,
by Riemann--Roch, give \(\epsilon=\mathcal O_S(p-q)\) for some \(q\ne p\), making
\(2p\sim2q\), contrary to very ampleness of \(K_S\). Fix \(\epsilon^2\simeq\mathcal
O_S\). The two sections \(\alpha^2,\alpha_\epsilon^2\) of \(\mathcal O_S(8)\) each
have \(b=64\) double zeros, and their square-root covers on the complement extend
respectively to the split and the connected double cover of \(S\).

Lift them to degree-eight polynomials \(P\) (the Koszul resolution shows
surjectivity of restriction). In each case take a degree-eight \(Q\) nonzero over
the zeros of the chosen section. The families are
\begin{equation}\label{eq:double}
 w^2=GF+t^2P+t^3Q
\end{equation}
in the total space of \(\mathcal O_{\PP^3}(4)\). They are finite flat double covers
of \(\PP^3_R\). Adjunction and the double-cover decomposition give trivial relative
canonical line and \(H^1(\mathcal O)=H^2(\mathcal O)=0\) on smooth fibres.

Near \(S\), relative Morse reduction in the three normal variables \(w,G,F\) gives
\(q(x)=t^2A(a,t)\), where \(a\) is a curve coordinate, \(q\) is a nondegenerate
ternary quadratic form, and \(A(a,0)=P|_S\). At double zeros \(\partial_tA\) is a
unit. The normal Morse translation starts at order \(t^2\). Univariate Morse
reduction there, followed by scaling by a unit, gives
\(q(x)=t^2(a^2+t)\), preserving the parameter \(t\). This proves the claimed
equality of exceptional local analytic models and generic smoothness near \(S\).
Away from \(S\) smoothness follows from smoothness of the central fibre there and
properness.

Blow up \(S\) in the total space. The strict and exceptional components \(D,E\) have
\((N,\nu)=(1,0),(1,1)\). The ambient blowup Jacobian has order three and the
equation has order two. In the \(t\)-pivot the exceptional equation is
\(q(X)=A(a,0)\), with one ordinary threefold node at each double zero. The total
space there is smooth and the map is \(t=q(X)-a^2\).

Blow up those \(b\) smooth total-space points. The resulting components
\(F_j\simeq\PP^3\) have \(N=2\). For the normalized gauge the logarithmic order is
\(4-2+2=4\), the final \(2\) being the pullback of the previous \(t\)-order-one
factor. The new \(E\cap F_j\) is a smooth quadric surface and does not meet \(D\).
The intersection \(D\cap E\) is a smooth conic bundle over \(S\). These charts are
SNC. In particular both decorated complexes have precisely \(D(1,0)\)--\(E(1,1)\)
and the \(b\) separate leaves \(F_j(2,4)\) meeting \(E\).

\subsection{Testing the candidate of slope minus one}
Only the divisor \(E\) contributes the candidate \(-1\). To see whether it survives we isolate the coefficient of its factor. Write
\[
 P_D=\frac{T}{1-T},\quad
 P_E=\frac{T}{\LL-T},\quad
 P_F=\frac{\LL^{-4}T^2}{1-\LL^{-4}T^2}.
\]
The part multiplying \(P_E\) in \eqref{eq:snc} is
\begin{equation}\label{eq:doublebracket}
 [E^\circ]+(\LL-1)[D\cap E]P_D
      +(\LL-1)\sum_j[E\cap F_j]P_F .
\end{equation}
All angular covers in \eqref{eq:doublebracket} are trivial because \(E\) has
multiplicity one. Put \(U=S\setminus\{b\text{ zeros}\}\). The open exceptional
component over \(U\) is a smooth affine quadric surface bundle. Its \(H^4_c\) is the
constant class of weight four and its \(H^2_c\) is the Tate weight-two class twisted
by the square-root local system of \(A\). Indeed, compactify a fibre by a smooth
quadric surface with a conic at infinity. The primitive difference of the two ruling
classes is reversed by the nontrivial orientation character of the square root. Over
a zero of \(A\), the open quadric cone minus its vertex has class \(\LL^2-1\). The
conics \(D\cap E\) have class \((1+\LL)[S]\), since the normal ternary form is the
split form on the three copies of the same line over \(S\).

Take the ordinary Hodge--Deligne realization, write \(q_0=uv\), and evaluate
\eqref{eq:doublebracket} at \(T=q_0\). The \(D\)-term gives \(-q_0(1+q_0)E_c(S)\).
Each \(F_j\)-term gives \(1+q_0\), since \([E\cap F_j]\) realizes to \((1+q_0)^2\).
Combining the contributions over \(U\) and its complement gives
\[
 q_0\bigl(E_c(S,\mathcal L)-E_c(S)\bigr),
\]
where \(\mathcal L\) is the square-root character, extended over the double zeros.

\paragraph{The connected cover.}
If the cover is connected, \(\mathcal L\) is nontrivial of order two. Its compact
Hodge polynomial has zero constant term, whereas \(E_c(S)\) has constant term one.
The bracket is nonzero and \(T=q_0\) is a genuine simple Hodge pole.

\paragraph{The split cover.}
If the cover is split, the quadric bundle over \(U\) is Zariski locally trivial with
fixed affine quadric as fibre by division by \(\alpha\), and
\[
 [E^\circ]=(\LL^2+\LL)[U]+b(\LL^2-1)
           =\LL[D\cap E]-b(1+\LL).
\]
Thus the numerator of \eqref{eq:doublebracket}, after clearing the \(D,F\)
binomials, vanishes at \(T=\LL\) in the raw ring. Division by the monic \(T-\LL\)
cancels \(P_E\) exactly. No realization is used for this absence.

\subsection{What the topological specialization detects}
The two orientation characters have the same rank, so the Euler characteristic
calculation gives the same answer in both cases. One has \(\chi(S)=-64\). A quartic
K3 surface has Euler characteristic \(24\), so
\(\chi(X_0)=2\chi(\PP^3)-\chi(V(G)\cup V(F))=-40+\chi(S)\).
Resolving the transverse \(A_1\) replaces each point of \(S\) by a conic in \(D\). Therefore \(\chi(D)=-168\). The remaining values are
\[
 \chi(D^\circ)=-40,\quad \chi(E^\circ)=-256,\quad
 \chi(D\cap E)=-128,\quad
 \chi(F_j^\circ)=0,\quad\chi(E\cap F_j)=4 .
\]
The specialization of \eqref{eq:snc}, forgetting the finite covers for the
topological zeta function with each base-stratum Euler coefficient, is
\[
 -\frac{40}{s}-\frac{256}{s+1}-\frac{128}{s(s+1)}
   +\frac{256}{(s+1)(2s+4)}
 =-\frac{168}{s}-\frac{128}{s+2}.
\]
The poles at \(0,-2\) can also be checked directly in the Hodge realization. At
\(T=1\) one has \((q_0-1)P_E(1)=1\). Thus the coefficient of \(P_D\) is
\(E_c(D^\circ)+E_c(D\cap E)=E_c(D)\), with nonzero top Tate coefficient from the
proper threefold \(D\).

At \(T=q_0^2\) the open angular cover of \(F_j^\circ\) is a smooth affine
three-dimensional quadric \(q_4=1\). Indeed the quadratic homogeneous leading term
of the map is nondegenerate in the four total-space variables. Its Hodge polynomial
is \(q_0^3-q_0\), by compactification to a smooth projective three-quadric with a
quadric surface removed. The pole bracket per \(F_j\) is therefore
\[
 q_0^3-q_0+(q_0-1)(1+q_0)^2\frac{q_0}{1-q_0}
   = -2q_0(q_0+1)\ne0.
\]
Thus the two stated Hodge pole sets are distinct as claimed.

\section{Recovering motivic coefficients from two moving marks}\label{sec:lift}

On a product chart \(\prod U_i^{e_i}=F(x,t)\), the contribution of a prescribed arc
in the base depends on the order and leading coefficient of \(F\) along that arc.
Theorem~\ref{th:lift} requires us to recover both quantities from the existence of
lifts, then use them without discarding the cyclic actions. A second issue arises
when the order is unbounded. We will integrate that entire region by solving for a
base coordinate.

Write \(z\) for the source coordinate, \(s\) for the separation between the two
marks, and \(P=z(z-s)\). A record at a mark consists of coefficients of the
restriction there, viewed as a series in \(s\). The restrictions at \(z=0\) and
\(z=s\) must come from one solution over \(\C[[z,s]]\). Factoriality of this
two-dimensional source ring gives the following constraint.

\begin{lemma}[Opposite records]\label{lem:gap}
Let \(A\in\C[[z,s]]^\times\) and \(g>0\). Consider solutions of \(UV=P^g A\) whose restrictions to the two marks satisfy
\[
 V(0,s)=U(s,s)=0,\qquad U(0,s)\ne0,\quad V(s,s)\ne0 .
\]
Then \(\ord_s U(0,s)=\ord_s V(s,s)=g\) and the product of their signed leading gap
coefficients, with sign \((-1)^g\) on the first, is \(A(0,0)\). Conversely every
nonzero pair with this product occurs.
\end{lemma}
\begin{proof}
The primes \(z,z-s\) are the only prime factors of \(P^g A\). Since \(U\) is nonzero
at the first mark and \(V\) is nonzero at the second, unique factorization gives
\[
 U=(z-s)^g a,\qquad V=z^g b,\qquad ab=A,\quad a,b\in\C[[z,s]]^\times .
\]
Restriction to the two marks gives the assertions. For the converse take \(a\) to be the prescribed signed constant and \(b=A/a\).
\end{proof}

This lemma works in algebraic parameter families. It recovers the graph of the
leading-coefficient relation as the prescribed section varies.

The same argument applies with weights. For \(U^{e_1}V^{e_2}=P^g A\), opposite
records of the same kind require the gap orders to be \(g/e_1\) and \(g/e_2\). If
both are integers, the signed leading values \(a_0,b_0\) satisfy
\(a_0^{e_1}b_0^{e_2}=A(0,0)\).
This is the actual Kummer relation, including its finite components. Whether a
field-valued leading solution lifts to a unit solution in the formal ring is
determined by the leading equation. A unit congruent to \(1\) has all positive
integral roots there. No connected components of the leading solution space are
identified in making this assertion.

\subsection{Reading orders and leading coefficients along a base arc}
Let \(\gamma(w)\) be a base arc, with \(t=w^m\) and \(x=x(w)\), and let
\(f_\gamma=F(x(w),w^m)\). Place the same arc at both marks by setting \(w=P\) for an
ordinary conic. Write \(\ell=\ord_w f_\gamma\) and \(\ac(f_\gamma)\) for its leading
coefficient when finite.

For an ordered product with all \(e_i=1\), put \(U_i=P Z_i\) to keep all marks
centred in the prescribed tube and fix \(Z_3,\ldots,Z_r=1\). If \(f_\gamma\) has
finite order \(\ell>r\), the equation for \(Z_1,Z_2\) is \(Z_1Z_2=P^{\ell-r}\) times
a unit. Their opposite records give \(\ell\) and \(\ac(f_\gamma)\). If \(\ell=r\)
both records are units and their product gives the angular coefficient. If
\(\ell<r\) there is no centred lift with these imposed lower orders, and this sector
makes no contribution to the ordinary product tube. If \(f_\gamma\) vanishes
identically, there are lifts with product zero but neither opposite nonzero records
nor unit records.

For a weighted product two obstructions arise. The order can be too small to centre
all the variables by a prescribed substitution, and it may fail to be divisible by
the relevant weights. One common change on the two-mark source resolves both. Put
\(c=\operatorname{lcm}(e_1,e_2)\) and choose a multiple \(D\) of \(c\) with
\(D>c\sum_i e_i\). Substitute \(w=P^D\), put \(U_i=P^c Z_i\), and again fix
\(Z_3,\ldots,Z_r=1\). For any finite \(\ell\geq1\) the exponent
\[
           g=D\ell-c\sum_i e_i
\]
is positive and divisible by \(e_1,e_2\). The weighted opposite records determine
\(g\), hence \(\ell\), and their signed leading values recover \(\ac(f_\gamma)\).
Arcs of order zero are recognized at the base point of \(F\), and contribute no
centred product solution. An infinite order is detected by the absence of both
weighted opposite records and unit records together with the presence of
zero-product lifts.

All these tests give constructible data on bounded base jets whenever only finite
orders up to a prescribed bound are distinguished. The extra lift in the parameter
\(s\) does not replace the original \(\mu_m\)-action by a different action on the
jets being integrated. For instance, for \(w=P^D\) the source rotation
\(w\mapsto\zeta w\) lifts by simultaneous \(z,s\mapsto\beta(z,s)\) with
\(\beta^{2D}=\zeta\). The appropriately signed product of the leading coefficients
transforms by \(\beta^{2D\ell}=\zeta^\ell\) after restoring the divided powers. Thus
the graph of the angular coefficient descends to the original source \(\mu_m\),
regardless of the chosen lift. The leading units of the actual product arcs carry
their original characters.

\paragraph{Recovering the Newton data.}
For the last assertion of Theorem~\ref{th:lift} take \(x_j=X_jP^{E p_j}\),
\(t=P^E\), for positive rational \(p_j\) and \(E\) clearing the denominators. In an
ordinary conic \(UV=-F(x,t)\) the expected order is \(E\ell\), where
\[
 \ell=\min_{(\gamma,k)\in\operatorname{supp}F}
       \bigl(\langle p,\gamma\rangle+k\bigr).
\]
When this order is attained, the signed angular product is \(-F_\sigma(X,1)\), for
\(\sigma\) the minimizing face. An order jump detects precisely the zero locus of
this polynomial. The weighted and centred variants recover the same information
after subtracting their known divisions. For bounded support, partition the space of
positive weights by the finitely many hyperplanes where two exponents have the same
weight. Probes on the chambers and their faces recover all the minimizing face
polynomials for those weights, and their boundary limits recover the corresponding
exposed data. No uniform bound on the number of probes is asserted for arbitrary
formal series.

\subsection{Integrating a product tube}
We next pass from this information on individual arcs to classes of families. No
Newton nondegeneracy is needed. In the cylinder measure underlying \eqref{eq:snc}, a
free jet coefficient contributes \(\LL\) and a one-variable shell of order
\(k\geq1\) has measure \((\LL-1)\LL^{-k}\) relative to the centred full ball. The
affine-bundle relation makes these statements equivariant for the original source
rotations. The relative residue form determines the additional weight of each shell.

\paragraph{A finite cutoff.}
Fix \(m\). We want a bound beyond which \(F\) itself can be used as a coordinate on
small balls. On a quasi-compact exact product chart the generic smoothness
assumption gives
\[
 t^B\in (F,F_{x_1},\ldots,F_{x_d})
\]
for some \(B\), where \(d\) is the number of smooth base variables other than \(t\).
If the chart has no base variables or the high region below is empty, the subsequent
derivative-pivot step is omitted. Otherwise the inclusion follows because a point
with \(F=F_{x_1}=\cdots=F_{x_d}=0\) in the generic formal chart would be singular at
\(U_i=0\) for all \(i\). One may work with finitely many affine formal charts.
Smooth changes of base coordinates do not change the calculation. Choose
\(K>3Bm+1+\sum_i e_i\).

\paragraph{Orders below the cutoff.}
For finite orders \(\ell<K\) of \(F\) the gap test determines the needed base
cylinders and angular functions. For every tuple \(k_i\geq1\) with \(\sum e_i
k_i=\ell\) the angular variables satisfy the actual relation
\[
 \prod_{i=1}^{r}a_i^{e_i}=\ac(F),\qquad a_i\in\Gm .
\]
After the leading equation all additional constrained jet coefficients are solved
linearly, because the derivative of the angular product in any leading unit
direction is a unit. The remaining factors are affine jet bundles. The action on
\(a_i\) is \(a_i\mapsto\zeta^{k_i}a_i\), and the fibre gauge is computed by
eliminating \(U_r\), which gives
\[
 \frac{U_r\,dU_1\wedge\cdots\wedge dU_{r-1}\wedge dx}
      {e_r \prod U_i^{e_i}} .
\]
All orders in this expression are fixed by the tuple. Thus the whole contribution of
each finite shell is determined in the raw equivariant ring. For example when all
\(e_i=1\) the contribution of the product variables in the logarithmic gauge is
\(\binom{\ell-1}{r-1}(\LL-1)^{r-1}\), over the base cylinder with its recorded angular function.

\paragraph{All remaining orders at once.}
It remains to integrate \(\ord_w F(\gamma)\geq K\), including arcs on which
\(F(\gamma)=0\). There is a pivot \(x_i\) with \(e=\ord_w F_{x_i}(\gamma)\leq Bm\).
Choose the first pivot of minimal order. The order \(e\) itself is readable from the
same tests. Perturb \(x_i\) by \(w^{Bm+1}c_0\) with \(c_0\in\C^\times\). Taylor
expansion shows that if the derivative order is \(\leq Bm\) then the order of the
perturbed \(F\) is \(Bm+1+e<K\). The quadratic error has strictly greater order. If
the derivative order is larger, no order \(\leq 2Bm+1\) occurs. No choice of a
generic perturbation is needed for the leading order.

Over a cylinder of the other base coordinates, partition the pivot coordinate into
balls of radius \(K-e\). On such a ball, \(F\) is a coordinate on its target
\(w^K\C[[w]]\). Its linearized change has order \(e\) and the higher terms give a
strict contraction. This is the ordinary inverse Hensel argument, uniformly on the
fixed leading derivative cylinder. The equation \(F=\prod U_i^{e_i}\) can therefore
be solved in \(x_i\) for exactly the centred product coordinates with \(\sum_i
e_i\ord U_i\geq K\). The measure for the gauge is \(\LL^e\) times the ordinary
measure in these \(r\) variables and the other base variables, with the fixed
overall power of \(t\) restored at the end. The measure of the indicated product set
is the finite complement
\[
 1-\!\!\sum_{\substack{k_i\geq1\\\sum e_i k_i<K}}
             (\LL-1)^r\,\LL^{-\sum_i k_i}.
\]
It does not use a convergent infinite sum in a dimension completion. In the unweighted case \(r=2\), it is also
\((K-2)(\LL-1)\LL^{1-K}+\LL^{2-K}\).
The construction and the chosen pivot are invariant under source rotation. After
finite truncation the free correction coefficients form equivariant affine bundles.
This completes the fixed-\(m\) computation.

\subsection{From the local counts to the series}
The finite partition by centres in Theorem~\ref{th:lift} makes these contributions
disjoint and additive. At a single complex point a formal analytic coordinate change
induces algebraic maps on bounded centred jet spaces. Over a positive-dimensional
stratum we have assumed an algebraic comparison of these jets, as required to apply
the scissor relation. The log-toroidal pieces use their supplied angular data and
the ordinary formula. This proves coefficientwise recovery.

Suppose first that a single product \(D(T)\) of binomials is a known denominator and
\(\deg(DZ)\leq B_0\). Multiplying the coefficients through degree \(B_0\) by \(D\)
gives the entire numerator. More generally, suppose only bounds \(B_0,B_1\) on
numerator and denominator degrees are known. If \(P/D\) and \(P'/D'\) agree through
degree \(B_0+B_1\), then the polynomial \(PD'-P'D\) has degree at most \(B_0+B_1\)
and vanishes through that degree. The two series therefore agree, since both
denominators have constant coefficient one. This argument determines the series and
hence its allowable slope presentations over the raw Grothendieck ring. It leaves
open the separate question of deciding arbitrary equalities in that ring. This
proves Theorem~\ref{th:lift}.

\begin{remark}
Full base-marked liftability even distinguishes the defining principal ideals of
exact ordered conics. It tests \(\ord F\) on every relative base arc. Arcs with
\(t\ne0\) as a series can be reparametrized to \(t=w^m\) by taking a unit root. Arcs
contained in \(t=0\) are approximated to arbitrarily high order by such arcs.
Equality of all the tested orders therefore gives equality of the integral closures
of the two ideals, by the arc criterion (or by testing transverse arcs on a
simultaneous embedded resolution). Principal ideals on the regular marked base are
integrally closed, so \(F\) changes only by a unit. The argument uses the full
family-lift relation at the level of arcs.
\end{remark}

\section{Mixed smoothings along a transverse \texorpdfstring{\(D\)}{D}-curve}\label{sec:norm}

\begin{definition}[The charts in Theorem~\ref{th:D}]\label{def:Dcharts}
Use the given smoothing parameter \(t\), and let \(w\) be a local
coordinate along a singular curve \(S\). We require an algebraic
formal chart over the complement of a finite subset of \(S\) and
an analytic chart at each omitted point. In these charts the family
and its volume form are given by
\[
 x^2-zy^2+B(w,t)y+P(z,w,t)=0,\qquad
 P(z,w,0)=\text{unit}\cdot z^d,\qquad
 \omega=\frac{dy\wedge dz\wedge dw}{2x},
 \qquad d\geq3 ,
\]
where the form is specified up to a unit and a common power of
\(t\). Compatible line-bundle coordinates are allowed on the open
part. Put \(A=P(0,w,t)\).
\begin{enumerate}
\item On the open part, \(B=t^c\cdot\text{unit}\) and
\(A=t^b\cdot\text{unit}\) for integers \(b,c\geq1\).
\item At an omitted point take \(w=0\) there. Allow additional
factors \(w^{e_B}\) in \(B\) and \(w^{e_A}\) in \(A\), where
\(e_A,e_B\in\{0,1\}\). If both factors occur, their zero sections
must coincide over the base.
\item In each point chart consider the Laurent expression
\(P'=P+B^2/(4z)\) in \(z,w,t\). We call a compact face
\emph{physical} if it admits a positive normal \((a,k,n_0)\)
exposing it with
\[
              a<\min(bn_0+e_Ak,cn_0+e_Bk).
\]
We require Newton nondegeneracy on these faces and their edges.
This means that the zero hypersurface of each corresponding
Laurent initial polynomial is smooth in its torus.
\end{enumerate}
\end{definition}

We prove Theorem~\ref{th:D}. The term \(B y\) creates the main difficulty. Completing the square gives the norm equation
\[
        x^2-z\left(y-\frac{B}{2z}\right)^2=-P',
        \qquad P'=P+\frac{B^2}{4z}.
\]
It also introduces a pole at \(z=0\). Thus the change of coordinates makes sense on
centred arcs only where \(B/z\) has positive order. Even there the Laurent term can
create a facet whose phase is missing from monodromy.

We first compute directly in the original coordinates when the order of \(z\) is
large. In the complementary region the norm equation relates the possible
denominators to a family of curves. Over a general point of \(S\) the Puiseux
expansions of their roots detect the phases. At the exceptional points a character
calculation leaves two possible types of triangle. For each we return to the motivic
integral and remove the candidate by a change of variables.

We use the volume form of the statement. A unit leaves all orders unchanged and a
common power of \(t\) merely translates the weights. Any ramification used to label
roots or toric components retains the inertia action for \(t\).

\subsection{Separating the two regions of the integral}

Fix \(t=u^N\), \(k=\ord_u w\), and put \(L_A=bN+e_A k\), \(L_B=cN+e_B k\) in a point
chart. In a generic chart use \(k=e_A=e_B=0\) in the order computations and
integrate the centre over the curve. Write \(a=\ord_u z\), and define the region of
large \(z\)-order, called the deep region, by
\[
 K=\left\lceil\min(L_A,L_B)-\varepsilon N\right\rceil,\qquad
 \ord_u z\geq K ,
\]
where \(\varepsilon>0\) is a small positive rational number. In this region the
orders of the terms of \(P-A\) are at least \(\min(dK,K+N)\). This puts them
strictly above the thresholds in the two calculations below. Finitely many small
\(N\) affected by rounding contribute only a polynomial.

The choice of \(\varepsilon\) is deliberately left free. An exponent of the form
\(rN+O(1)\) in the power of \(\LL^{-1}\), with the bounded term fixed on congruence
classes, gives a candidate of signed slope \(-r\) on summing over \(N\). We call
\(r\) the rate. By repeating the computation with different small cuts we will
discard rates that move with the cut.

\paragraph{The constant term controls the cutoff.}
If \(L_A+K\leq2L_B\), split by \(j=\ord_u y\) at \(2j+K=L_A\). Below or at that
threshold the \(z\)-derivative is governed by \(-y^2\). The terms \(B y\) and \(A\)
have orders at least \(K+2j\). There is a unique \(z\) in the \(K\)-ball precisely
when \(\ord x\geq j+\lceil K/2\rceil\). The derivative gives the residue gauge
\(dx\,dy\,dw/y^2\) up to a unit. Above the threshold \(zy^2\) and \(B y\) both have
order \(>L_A\), so Hensel in \(x\) gives the cover of square roots of \(-A\) when
the order is even. The \(z,y\) balls in that sector, or the \(x,y\) shells in the
first sector, have combined weight \(K/2+k\) up to parity constants.

\paragraph{The linear term controls the cutoff.}
If \(L_A+K>2L_B\), we have \(K=\lceil L_B-\varepsilon N\rceil\) up to harmless
endpoint rounding. Split instead at \(j=L_B-K\). Below or at it solve for \(z\)
exactly as above, since \(B y\) is above or at \(K+2j\) and \(P\) is strictly above
\(2L_B-K\). At larger \(j\) the derivative in \(y\) has order \(L_B\), and the
solution in that \(y\)-ball exists exactly when \(x^2\) has order at least
\(2L_B-K+1\). This gives the same rate \(K/2+k\) by the gauge \(dx\,dz\,dw/B\).

Both calculations use only affine balls, shells and the leading square-root covers
with their actions. Their endpoints are affine functions of \(k,N\) after fixing
residue classes for all rounding. At a switch of the two leading orders the small
perturbation changes the rate by a nonzero multiple of \(\varepsilon\), and at the
switch of the variable solved for, \(L_A-L_B=\varepsilon N+O(1)\) the change is
\(+\varepsilon/2\) or \(-2\varepsilon\) when \(e_A,e_B\) differ. If they agree there
is no interior switch. Unbounded \(k\) produces only Tate factors. Thus the deep
region introduces no fixed nonzero candidate slope.

\paragraph{The region where completing the square is valid.}
On the complement, \(a<K\) implies both \(L_A>a\) and \(L_B>a\). Thus \(B/z\) has
positive order, and \(\ord P'>a\) even before cancellation among the terms on the
initial face. Write \(l\) for the initial order of \(P'\) at \((a,k,N)\), and let
\(R(Z,W)\) be its initial in the leading units. Put \(q_x=\lceil l/2\rceil\),
\(q_y=\lceil(l-a)/2\rceil\). First take the region where each square term has order
at least \(l\) and substitute \(x=u^{q_x}X\), \(y-B/(2z)=u^{q_y}Y\). The leading
equation is
\begin{equation}\label{eq:Dangular}
 {\bf1}_{\,2q_x=l}X^2-{\bf1}_{\,a+2q_y=l}ZY^2+R(Z,W)=0.
\end{equation}
It is smooth along the relevant angular locus by the square derivatives or, where
both are absent, by Newton nondegeneracy and the weighted Euler identity. The
residue weight is
\[
 q_x+q_y+a+k-l=a/2+k+\bigl(2q_x-l+a+2q_y-l\bigr)/2 .
\]
It remains to consider cancellation below order \(l\). If \(a\) is odd this is
impossible because the two square terms have opposite parity of order. When \(a\) is
even the lower sectors use the actual cover \(\xi^2=Z\) and the two factors \(x\pm
\sqrt z(y-B/(2z))\). In a lower sector the smaller factor chooses its orientation
uniquely, and its order ranges from \(a/2+1\) to \(\lceil l/2\rceil-1\). The
logarithmic residue is \(d\log U\wedge dz\wedge dw/(2\sqrt z)\) up to sign and unit.
This gives rate \(a/2+k\) and a finite linear shell count. The remaining sectors
were already included in \eqref{eq:Dangular}.

On each Newton cone the angular variety is defined by the fixed active support. The
original source character on its support-difference lattice is constant after parity
and the finite congruences of that cone. Free torus directions contribute
equivariant affine-line complements. Consequently summing the lattice cones gives
rates \((a/2+k)/N\) on their extremal rays. The affine or linear counts can change
multiplicities but give no extra rates. Near the moving cutoff the only competing
leading terms of \(P'\) are \(A\) and \(B^2/(4z)\). Their orders agree on the wall
\[
 a=2L_B-L_A,\qquad
 \frac{a}{2N}+\frac{k}{N}
   =c-b/2+(1+e_B-e_A/2)\frac{k}{N}.
\]
The right hand side is strictly increasing in \(k/N\). Hence the cut intersection
moves with \(\varepsilon\). The calculations above retain the original equivariant
classes.

\paragraph{Removing rates that depend on the cut.}
After inverting the Tate factors \(1-\LL^j\), binomials at distinct rational rates
are comaximal. Indeed, eliminating powers of \(T\) gives the difference of distinct
powers of \(\LL\), now a unit. Thus if two presentations of the same function have
different lists of rates, we may retain only the rates common to the lists. To see
this, multiply both presentations by a common multiple of the shared factors. A
B\'ezout identity for the remaining relatively prime denominators then expresses the
product as a polynomial.

Varying the finitely many rational cuts arbitrarily slightly removes each artificial
rate unless it coincides with a genuine ray rate or a boundary edge of constant
rate. We address constant-rate edges in the final step. Lemma~\ref{lem:tate} then
returns the result to the raw ring with at most phase one added.

\subsection{Puiseux exponents along the open curve}
The polynomial controlling the norm equation is obtained by clearing its single
Laurent denominator. Its roots will play two roles. Their contacts determine the
motivic rates, and the coefficients of their square roots give the inertia
characters on the transverse vanishing cohomology.

Over the cofinite open of \(S\) consider the Weierstrass polynomial in \(z\) of
\[
 Q(z,w,t)=zP(z,w,t)+B(w,t)^2/4.
\]
Write it as \(Q=H Q_{\rm monic}\) with \(H\) a unit. Division of the equation by
\(H\) and multiplication of \(x,y\) by \(H^{-1/2}\) give the new \(y\)-coefficient
\(B/\sqrt H=B_0+zC\). A translation in \(y\) removes the \(zC\,y\) term. Completing
the square now gives \(Q_{\rm monic}\) as the effective polynomial. Thus in the
usual \(D_{d+1}\) deformation coordinates the signed square roots
\(r_i=\pm\sqrt{z_i}\) of the roots \(z_i\) of the monic polynomial give the Weyl
reflection representation on the transverse vanishing cohomology \cite{Slodowy}.
Their product in a choice of one root from each pair is a fixed nonzero scalar times
\(B_0\). This selects the even signed permutations. The generic polynomial is
separable. A repeated nonzero root would give a generic critical point in the
square-completed equation, whereas \(Q(0,w,t)\ne0\) on the generic curve.

\paragraph{Denominators from root contacts.}
After a common finite ramification and a finite \'etale cover of a smaller affine
open of \(S\), write the roots \(z_i\) as Puiseux series up to and including the
last exponent at which two roots separate. At any given order, group roots with the
same truncation into a cluster. We keep the finite cover parametrizing these
truncations, since its action enters the angular coefficient. An arc over the
original ramification index \(N\) which reaches a cluster has integral exponents in
the common nonzero truncation. Writing this truncation as \(C(u)\), put \(z=C(u)+u^j
Z\). For \(j\) strictly between successive orders of separation, the order of the
polynomial is affine, with coefficient of \(j\) equal to the number of roots in the
cluster. Removal of \(z\) subtracts its fixed first order. If the first order of the
cluster is \(pN\), then \(z/z_{\mathrm{prefix}}\) is a unit with constant term one
and may be absorbed into the square in \(y\). The high and lower norm calculations
just given now have gauge weight \(j-pN/2\) up to parity. Before a nonzero common
term is fixed the weight is \(j/2\).

At a contact exponent \(h\), partition the ball according to the distinct leading
coefficients of the smaller clusters, including the zero direction. After fixing the
residue class of \(N\), a nonintegral depth is crossed only in its zero direction.
At a terminal singleton the simple root makes the residual series in \(z\) a Hensel
coordinate, and the remaining balls have weight at that last cut. Concretely, in the
terminal ball the condition reduces to \(\ord(x^2-z_{\mathrm{prefix}}y^2)\) above
the prescribed threshold. For odd \(pN\) the two squares have independent ball
conditions, and for even \(pN\) the actual orienting cover reduces it to
paired-factor shells and one terminal ball. These partitions and their affine jet
corrections are equivariant, with the finite parameter spaces of the labels included
in the calculation. The only possible generic rates are \(p/2\) and \(h-p/2\),
besides phase \(1\).

\paragraph{From a rate to a transverse character.}
A root of order \(p\) gives a square root of order \(p/2\). For two roots of contact
\(h>p\), choose the square roots with the same initial term. Then
\[
 r_i-r_j=(z_i-z_j)/(r_i+r_j)
\]
has order \(h-p/2\). Thus at least one signed square root has a nonzero coefficient
at each predicted exponent. The vector of these coefficients changes sign under
exchange of the two square roots of each \(z_i\) and has the corresponding inertia
phase in the reflection representation. Hence every nonunit generic candidate phase
occurs on transverse vanishing cohomology.

\paragraph{Why the generic characters occur globally.}
The genus condition enters at this point. For a nonunit phase, \(R\psi\C[3]\) is
perverse on its support, which is the union of the curves \(S\). On a fixed curve
its usual cohomology sheaves are a sheaf \(A_1\) in degree \(-1\) and a punctual
sheaf in degree zero. On the cofinite open, \(A_1\) is the corresponding local
system \(\mathcal L\) of transverse degree-two cohomology. The map \(A_1\to
j_*\mathcal L\) is an injection with punctual cokernel by perversity. Thus
\(H^1(A_1)\to H^1(j_*\mathcal L)\) is surjective, and the latter is nonzero whenever
\(\mathcal L\ne0\). Its dimension is at least \((2g(S)-2)\operatorname{rk}\mathcal
L\), by the Euler formula on the curve, with the peripheral invariant corrections.
The \(H^1(A_1)\) term cannot be removed by a hypercohomology differential. This
gives a global \(H^3\)-eigenvalue.

Henceforth take a nonunit phase absent from global cohomology. It is therefore
absent from the transverse reflection representation on every open curve. Its nearby
complex, if nonzero at an exceptional point, is punctual there and would give a
global eigenspace.

\subsection{The character test at an exceptional point}
There are two ways for a character to occur in the cohomology of a degenerating
curve. It can occur on a compact component of a model after ramification, or in a
cycle of the graph recording how the components meet. We use both tests. A candidate
detected by neither test will have a very restricted Newton polygon.

Let \((a,k,n_0)\) be a primitive inward normal of a physical compact face of \(P'\). Here \(a,k,n_0>0\). Its candidate phase is
\(\lambda=\exp(-2\pi i(a/2+k)/n_0)\). Suppose throughout the test that
\(\lambda\ne1\) is absent from global cohomology. By the preceding paragraph even a
punctual class at this point would contradict that assumption.

\paragraph{From a curve to a threefold.} In the physical region pass to \(r^2=z\)
and to the spectral curve \(P'(r^2,w,t)=0\), with involution \(r\mapsto-r\). The
factors \(U,V=x\pm r(y-B/(2z))\) are exchanged by the involution. This reverses the
angular circle in \(UV=-P'\), so a class of the spectral curve that changes sign
gives an invariant class when tensored with the circle class.

Indeed, project \(UV=-P'\) to the spectral base. Off the discriminant the fibres
retract to a circle and on it to crossed discs. The first direct image is extension
by zero of the circle class. The connecting homomorphism for the pair of the base
and the discriminant gives the spectral \(H^1\) in degree three. On compact spectral
cycles the corresponding pairing is the usual intersection pairing. Sweep the
angular circle along a chain with edge on the discriminant, where the circle
contracts, and intersect with the dual swept chain. This construction occurs in the
open region \(z\ne0\) and \(B/z\) small, so the resulting compact cycles pair in the
original nearby fibre. Taking invariants on the double cover gives the asserted
transfer.

Moving the boundary of the physical region across the wall of equal orders above
removes at most a terminal annulus or disc for each sign. Indeed \(zP+B^2/4\) has at
most one deep root, \(z\sim -B^2/(4A)\), simple by Hensel on the half-line where it
exists. Removing those ends does not change the compact pairings.

\paragraph{Classes on components and in the graph.}
After a common ramification the usual toric plumbing of a Newton nondegenerate curve
gives compactified face curves joined by annuli along their common edges. To see
this, insert a toric subdivision at the Newton sides. On the normal torus to a face
one gets its initial curve. On an edge the roots are simple, and the smooth total
equation normal to each resulting node is analytically \(vw=u^j\) times a unit.
Resolving this node subdivides a neck and does not change its graph cohomology. Ends
on the outside generic curve are filled by discs on the boundary covering circle,
using the cycle decomposition of its finite boundary permutation. This retains the
original \(t\)-inertia action, since the finite deck action commutes with the
boundary permutation.

Contract the components to vertices and the joining annuli to edges. Each circuit in
the graph lifts to a cycle by joining successive endpoints inside a connected
component. Thus graph \(H^1\) injects into curve \(H^1\). Cohomology of each
compactified face curve also transfers, since its cycles and their duals can be
represented away from the annuli. These are compact classes of the filled curve and
lift back before filling, with the same pairings. At an outer vertex dominating the
punctured \(w\)-disc the \(H^0\)-permutation injects into the generic signed-root
permutation. At a compact vertex it is trivial. The joint character records the
inertia eigenvalue and the sign for the involution. Thus a vertical edge carrying
the joint character \((\lambda,-1)\) would give a nonzero class of that character in
graph cohomology. It could not be in the image of the vertex coboundary, since its
two incident vertex representations have no such character. The same absent phase
cannot appear in the cohomology of a compactified face curve.

\paragraph{Counting boundary points on a face curve.}
Consider the compactification of the angular curve for the chosen face, taking the quotient lattice
\[
 \Lambda=\{(i,j)\in\Z^2:ai+kj\equiv0\pmod{n_0}\}.
\]
Modulo this lattice the character in question is represented by \((1/2,1)\). The
half coordinate records the sign of \(r\) on \(r^2=z\). The quotient angular curve
has genus equal to the number of interior lattice points of its Newton polygon, and
the boundary directions and number of points are given by its primitive sides and
their lattice lengths. This follows either from toric adjunction or by the
intersection of the curve with the toric boundary. The rank-one character local
system on the complement of the boundary points has parabolic \(H^1\) of dimension
\(2g-2+q_1\) for a nontrivial character, where \(q_1\) counts the boundary points
with nontrivial local monodromy. This is the Euler formula for the intermediate
extension on a proper curve. If the phase is absent this dimension must vanish.
Hence the quotient genus is zero and at most two boundary points have nontrivial
local monodromy. At any boundary point on a vertical edge the local monodromy must
be nontrivial, since otherwise the graph test gives the character.

\paragraph{Which horizontal sides can have trivial monodromy?}
A side on \(z=0\) has nontrivial sign. The side on \(w=0\) can be trivial only when
\(\gcd(a,n_0)=1\). The new Laurent corner from the linear term is \((-1,2e_B)\).
\begin{itemize}
\item For \(e_B=0\) the corner \((-1,0)\) controls all directions with both
coordinates positive at \(n_0=0\). It gives no new trivial mixed side.
\item For \(e_A=e_B=1\) the new chain has vertices \((-1,2),(0,1),(d',0)\) for a
pure exponent \(d'>0\), with inward normals \((1,1)\) and \((1,d')\). Their pairings
with \((1/2,1)\) have half-integral numerator and are nontrivial.
\item For \(e_B=1,e_A=0\) the new side from \((-1,2)\) to \((0,0)\) has normal
\(h=(2,1)\). On an adjacent compact face the primitive normal in the dual lattice is
\(h/n_0\). Its pairing \(2/n_0\) is integral only for \(n_0=1,2\). At such a side
the only nonunit candidate is \(-1\). If the monodromy along \(w=0\) is also
trivial, \(n_0=2\) is impossible. The face relation then forces \(a\) even, contrary
to \(\gcd(a,n_0)=1\).
\end{itemize}
The outer end of the deep spectral root, in case \(e_A=1,e_B=0\), has horizontal
primitive direction proportional to \((-1,1)\) and also nontrivial local monodromy.
We call the side of normal \((2,1)\) the tilted side.

We now apply Pick's formula. A polygon has at least three boundary points counted
with lattice length, so at least one side must have trivial monodromy. If the only
such side is on \(w=0\), the two other sides must each have lattice length one. With
no interior lattice points, a triangle of base length \(b'\) then has doubled area
\(b'\), hence height one. Triviality on the base makes this the ordinary \(w\)-height.

 If the tilted side is the only trivial one, the triangle has height \(n_0\) in the
unquotiented \(h\)-grading. At height one the points \((0,1),(-1,3)\) are dominated
by lower monomials, and no apex is possible. At height two only \((1,0)\) can be the
apex, since \((0,2),(-1,4)\) are likewise dominated.

If both sides have trivial monodromy, the two sides from \((0,0)\) go to \((-1,2)\)
and \((d',0)\), and \(n_0=1\). For the triangle the genus is
\((d'+1-\gcd(d'+1,2))/2\), so \(d'=1\). For a quadrilateral the doubled area is at
least \(2d'+1\), whereas genus zero and two remaining primitive sides require
doubled area \(d'+1\). A larger polygon would have too many boundary points of
nontrivial monodromy. Thus the only tilted failure has projected triangle
\((-1,2),(0,0),(1,0)\).

\subsection{Cancelling the two exceptional triangles}
The character test alone gives no decision for these two shapes. Instead of testing
the character further, we recompute the integral on a neighbourhood of each
corresponding ray. The aim is to replace the fixed candidate by rates that vary with
the boundaries of that neighbourhood.

\paragraph{Height one over the horizontal axis.}
For the triangle of height one over \(w=0\), the function is linear in \(w\) to
leading order. In a small rational box around the rate point replace \(w\) by
\(P'/B_1(z,t)\), where \(B_1\) is the leading coefficient of \(w\). The derivative
is a unit at the normalized scale, the translation lies in the ball, and higher
terms strictly contract. Hence this is an affine Hensel change on the entire
indicated \(w\)-ball. Exact norm shells then integrate in \(x,y\) at the \(w\)-ball
threshold. The rate is \(a/(2N)+K_w/N\) when the \(w\)-ball starts at \(K_w\), with
only the movable endpoints of the box and no fixed facet rate. The angular
derivative and the \(\mu_N\)-actions are those of the Hensel change.

\paragraph{The tilted triangle.}
Here the linear term \(B y\) is useful. We go back to the original coordinates, in which the leading terms are
\[
 x^2-zy^2+t^cwy+t^b+t^{q}z
\]
up to unit coefficients, with \(a_0=b-q\), \(k_0=b-c-q/2\), \(j_0=q/2\). Set
\(A_0=(a_0-\varepsilon_z)N\), \(K_0=(k_0-\varepsilon_w)N\) and consider the region
\(\ord z\geq A_0,\ \ord w\geq K_0\), rounded integrally, with
\(0<\delta<\varepsilon_w<\delta+\varepsilon_z\).
There are two outer ranges of \(j=\ord y\) where we can solve for \(z\). The reason
to separate them is that the two coefficients of \(z\), namely \(-y^2\) and a unit
times \(t^q\), can cancel at \(2j=qN\).

For \(j=\ord y<(q/2-\delta)N\) the leading term of the derivative in \(z\) is
\(-y^2\) with constraint \(\ord x\ge j+\lceil A_0/2\rceil\). For \(j>(q/2+\delta)N\)
the \(t^q\)-term controls that derivative with constraint \(\ord x\ge
\lceil(A_0+qN)/2\rceil\). Indeed \(B y\) is above the respective thresholds by at
least \((\delta+\varepsilon_z-\varepsilon_w)N\). The constant term \(A\) is also
above them. Their only rates are movable box endpoints.

In the intervening band we solve instead for \(w\). The derivative in \(w\) has order \(cN+j\), and the condition is
\[
 \ord(x^2+z C(y))\ge L,\qquad
 L=cN+j+K_0<bN,\qquad
 C(y)=t^q\cdot\text{unit}-y^2 .
\]
The omitted terms and their derivatives remain strictly above the pivot thresholds
for sufficiently small cuts, by the gaps in the active face. If \(m_C=\ord C\) and
\(A_0+m_C\ge L\), the \(x\)-ball starts at \(\lceil L/2\rceil\) and \(z\) ranges
over its whole ball. If \(A_0+m_C<L\), the \(x\)-ball starts at
\(\lceil(A_0+m_C)/2\rceil\) and the \(z\)-ball, centred at \(-x^2/C\), has radius
exponent \(L-m_C\). The form is \(dx\,dy\,dz/(t^c y)\) up to a unit. Including the
\(y\)-shell measure, the two exponents are
\[
 A_0+j/2+K_0/2-cN/2,\qquad A_0/2-m_C/2+j+K_0
\]
up to parity constants. Off resonance \(m_C=\min(qN,2j)\). At \(j=qN/2\), the
variable \(C/t^q\) is a Hensel coordinate on the two leading branches, so its higher
order adds its ordinary shell measure. The switching endpoints of these affine sums
have rates represented by
\(A_0/2+K_0\), \(3A_0/2+qN/2-cN\), and \(3K_0/2+cN/2-qN/4\) in the resonant shell.
Each varies with the cuts. Hence the box computation gives only movable denominators
over the original \(\mu_N\), including at resonance.

\paragraph{Simultaneous removal of a rate.}
Several rays can contribute the same rate. We must check that changing the
calculation around one does not reintroduce the rate at another. First, two distinct
rays at this rate left over by the character test cannot be adjacent along an edge
of constant rate. Indeed, the equation \(a/2+k=\text{constant}\) on their normals
would require \(2\Delta i=\Delta j\) on the projected common polygon edge. This is
impossible for an edge of a triangle of \(w\)-height one or for an edge of the
tilted triangle above.

Take the cuts sufficiently close to each such ray. Intersections of the upward boxes
at distinct target rays then have coordinate lower bounds with
\(A_{\max}/2+K_{\max}\) strictly larger than the target. In the outer region all
weights are \(a/2+k\). In the deep region use the same \(A/B\) pivots with the
stronger lower bound on \(z\). If that bound exceeds the smaller of \(L_A,L_B\), the
full square or linear pivot gives rate at least \(A_{\max}/2+k\). Thus
inclusion--exclusion of the boxes does not restore the target. The clipped
complement and the box computations have only movable artificial endpoints. The
comparison of denominators and Lemma~\ref{lem:tate} remove every rate whose phase is
globally absent. This proves Theorem~\ref{th:D}.

\end{document}